\documentclass[11pt,a4paper]{article}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=25mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{navy}{RGB}{16,57,86}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}
\hypersetup{pdftitle={Two-regular subhypergraphs of linear four-graphs below the exponent three halves},
  pdfauthor={Zhihan Wang},pdfsubject={Extremal combinatorics}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\KL}{KL}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}

\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\sym}{\mathbin{\triangle}}

\newcommand{\cB}{\mathcal B}

\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}

\newcommand{\gap}{\mathcal D}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cl}[1]{\left\lceil #1\right\rceil}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\numberwithin{equation}{section}
\newcommand{\cC}{\mathcal C}

\newcommand{\cF}{\mathcal F}

\newcommand{\code}[1]{\texttt{\small #1}}
\title{Two-regular subhypergraphs of linear four-graphs\\below the exponent $3/2$}
\author{Zhihan Wang\thanks{Contributor ORCID
\href{https://orcid.org/0009-0007-5816-8489}{0009-0007-5816-8489}.
The research, proofs, writing and Lean formalization made extensive use
of AI. Section~\ref{sec:formal} describes the contributions and verification.}}
\date{}
\begin{document}
\maketitle
\makeatletter
\def\@oddhead{\normalfont\footnotesize\color{navy}%
  \textsc{Z. Wang}\hfil\rightmark}
\renewcommand{\sectionmark}[1]{\markright{\thesection\enspace #1}}
\makeatother

\begin{abstract}
For all sufficiently large $n$, every linear $4$-uniform hypergraph
on $n$ vertices with at least $n^{1.481}$ edges contains a nonempty
subfamily in which every vertex has degree zero or two. This saves
$19/1000$ in the exponent over the previous bound
$O(n^{3/2}(\log n)^{12})$. We first use the two largest degree scales
on an edge to reduce to a four-partite family with one small part.
We pair the vertices in that part by joining small configurations
along a closed random walk. A comparison of endpoint mutual information
at two time scales controls the effect of conditioning the walk to
close. We encode the vertices still used once as coordinates in a graph of
matchings. An entropy argument with a penalty for intersections gives
a closed walk on which each coordinate changes at most twice. The extremal
bound and a separate maximum-degree estimate are formalized in Lean~4.
\end{abstract}

\section{Introduction}

A graph on $n\ge1$ vertices with $n$ edges contains a cycle. One way to
state this fact is that some nonempty subset of its edges has degree
zero or two at every vertex. How many edges force the same conclusion
when each edge has four vertices and two edges can still meet in at
most one vertex?

A hypergraph is a family of distinct sets. It is \emph{linear} if two
different edges intersect in at most one vertex, and $r$-uniform if
each edge has $r$ vertices. We call a nonempty subfamily $F$ with
$d_F(v)\in\{0,2\}$ at every vertex a \emph{witness}. This is a
two-regular subhypergraph on its support. There are no connectivity,
spanning or inducedness conditions. Let $f^{(r)}_2(n)$ be the maximum
number of edges of a linear $r$-uniform hypergraph on $n$ vertices
without a witness.

\begin{theorem}\label{thm:main}
For all sufficiently large integers $n$,
\[
                  f^{(4)}_2(n)<n^{1481/1000}.
\]
\end{theorem}

Janzer, Sudakov and Tomon~\cite[Theorems 1.1 and 1.3]{JST} proved
$f^{(3)}_2(n)=n^{1+o(1)}$, settling a conjecture of Dellamonica
et al.~\cite{DH}, and obtained, for every fixed $r\ge4$,
\[
 n^{2-2/(r-1)}\ll_r f^{(r)}_2(n)
 \ll_r n^{2-1/(r-1)}(\log n)^{O_r(1)}.
\]
Wang~\cite[Corollary 11]{Slips} removed the logarithmic factor from
this upper bound, even when forbidding two vertex-disjoint witnesses.
Wang~\cite[Theorem 1 and Corollary 2]{Wang} then obtained
$O_r(n^{2-1/(r-2)}(\log n)^{2r+4})$, with a sublinear bound on the
size of the witness. For four-graphs this gives the threshold
$O(n^{3/2}(\log n)^{12})$. Our result gives
\[
                n^{4/3}\ll f^{(4)}_2(n)<n^{3/2-19/1000}.
\]
The correct exponent remains open. We do not obtain the size bound
on the witness from~\cite{Wang} at the new threshold.

\subsection{An obstruction to the projection argument}

In the four-uniform case of~\cite{Wang}, one projects each edge
onto its two vertices of smallest degree and uses the two other
vertices as colours. Write $m=nc$ for the edge count. Up to
logarithmic factors the worst-case weight retained by restricting
the palette is of order $c/n$ per edge. Finding many short rainbow
cycles in this projection requires the retained weight to dominate
$n$, which leads to $c^2\gtrsim n$.

The loss can occur even with complete freedom to correlate the
choice of colours. For a prime $p>2$ let $X\subset\mathbb F_p$ have
size $c<p$. On $X$ and three disjoint copies of $\mathbb F_p$, take
all $pc$ edges
\[
                 (x,i,i+x,i+2x),\qquad x\in X,\ i\in\mathbb F_p .
\]
Every pair of entries determines the edge. The degrees on an edge
are $p,c,c,c$. If $X$ always supplies the first colour and only $O(c)$
colours are available in total, at most $O(c^2)$ edges can be used,
even if the second colour may be chosen from any of the other parts.
Indeed, each possible second colour lies in only $c$ edges. This is
an obstruction to that palette restriction. We make no claim that
this example avoids a witness.

The asymmetric degrees in this example suggest a way forward.
Section~\ref{sec:reduction} gives a projection estimate retaining two
degree parameters. One consequence is the following bound.

\begin{theorem}\label{thm:degree}
For each $\xi>0$ there is a constant $C_\xi$ such that every linear
four-graph on $n$ vertices with maximum degree at most $\Delta$ and
no witness has at most $C_\xi n^{1+\xi}\sqrt{\Delta}$ edges.
\end{theorem}

The more precise estimate forces a putative counterexample to
Theorem~\ref{thm:main} into four parts $X,V_1,V_2,V_3$. The part $X$
has size at most $n^{.519+o(1)}$. Its vertices act as colours on a
linear triple system, each colour class a matching. The other three
parts have maximum degree at most $n^{.5+o(1)}$.

\subsection{Two uses of closed walks}

A first task is to use each selected colour from $X$ exactly twice.
We start with a central edge and two or three leaves, each meeting
the centre at a different vertex outside $X$. We call such a
configuration a row. A leaf and the centre already account for two
occurrences of their common vertex. We arrange rows in columns, pair
some colours inside columns, and use pairs of the other colours as
endpoints of edges of an auxiliary bipartite multigraph. Traversing
a closed walk pairs the colours on successive columns. To control
the cost of closing this walk we compare the mutual information
between its endpoints at two different lengths. We can then impose
simultaneous restrictions at almost the same cost as on an open walk,
while allowing one column to be tested by an arbitrary event.

The resulting collection of hyperedges is a block. Its internal
vertices have degree two and its exterior vertices have degree one.
A second closed walk, now in a graph of states, must match up the
exterior vertices of different blocks. Each step toggles membership
of the exterior vertices of one block. Related graphs of subsets,
often called Kikuchi graphs, are used to produce even covers
in~\cite{AGKM,HKM,HKMCS} and discussed in~\cite[Section 1.2]{Lin}.
For comparison, at $n^{1.481}$ edges the hypergraph Moore bound
\cite[Theorem 1.2]{BKNPW}, \cite[Theorem 1.1]{SH} gives an even
cover with $O(n^{.519}\log n)$ edges, by taking its size parameter
to be a sufficiently large constant times $n^{.519}$ rounded up.
Even covers allow degree four or higher. We prove a criterion
ensuring that every coordinate changes at most twice and that
no internal vertex is reused.

The criterion builds on the random palette method for rainbow
cycles~\cite{ABS,Lin}. We follow Lin~\cite[Sections 1.2 and 4.1]{Lin}
in differentiating an expectation over palettes. Our variational problem puts a
probability distribution on reachable states and minimizes an entropy
deficit plus a quadratic penalty for intersections. The penalty permits
a larger multiplicity for removing a given vertex than for inserting
one. This asymmetry is essential in the application.

A second difficulty is that two or three exterior positions can be
highly correlated. We partition those positions into packets, and use
a matching of possible values for each packet as part of a state.
A selection of dense rectangles determines which positions need to
be grouped and which leaves should be kept. One of the tightest estimates is needed
when one prescribes a single new exterior vertex in addition to old packets. The count must then save slightly more than twice
the exponent governing the size of a matching.

\paragraph{Guide to the proof.}
There are two useful ways to read the argument. To see why the
degrees come out exactly right, start with
Proposition~\ref{prop:states} in Section~\ref{sec:packets}.
It reduces the theorem to three conditions on the rows and their
distribution in blocks. Lemma~\ref{lem:wiring} in
Section~\ref{sec:wiring} replaces the distributional condition by
counts on one or two rows. The two walk results used in these
reductions, Lemma~\ref{lem:bridge} and Theorem~\ref{thm:walk},
are proved in Sections~\ref{sec:bridge} and~\ref{sec:walk}.

To track the exponent, follow the degree reduction in
Section~\ref{sec:reduction} by the choice of rectangles and packets in
Sections~\ref{sec:peel} and~\ref{sec:choices}. The resulting numerical
estimates are verified for the two possible shapes of a row in
Sections~\ref{sec:stars} and~\ref{sec:forks}. Section~\ref{sec:formal}
gives explicit choices for the small errors and a guide to the
formal proof. All logarithms are natural unless a base is specified.
Terminating decimals denote exact rationals.

\section{Degree reduction}\label{sec:reduction}

Throughout this section all hypergraphs are linear and four-uniform.
We record the projection argument we need from
\cite[Lemmas 4--6 and 8--10]{Wang}, with the constants specialized to
two colours. The following proofs are included to make the dependence
on the degree parameters explicit.

\subsection{Short cycles and equal palettes}

In this subsection every hyperedge consists of two \emph{base} vertices
and two \emph{colours}, with the base and colour sets disjoint. Projecting
onto the two bases gives a simple graph, and each colour appears on a
matching, by linearity. A cycle is \emph{rainbow} if all colour occurrences
along it are distinct.

\begin{lemma}\label{lem:cycle}
Let $d,k$ be positive integers, $n<d^k$ and $D=2d(2k)^2$. A projection
on at most $n$ vertices with more than $Dn$ edges contains a rainbow
cycle of length at most $2k$.
\end{lemma}
\begin{proof}
Repeatedly remove base vertices of degree below $D$. This removes at
most $Dn$ edges. On the nonisolated remainder let $Q$ denote the
normalized adjacency matrix, with entries $(d_ud_v)^{-1/2}$ on edges
$uv$ of the graph with current degrees $d_u,d_v$. Let $B_z$ be the
restriction to edges carrying colour $z$, with all other entries zero.
The matrices $B_z^2$ are diagonal, and
$\sum_z(B_z^2)_{uu}=2\sum_{v\sim u}1/(d_ud_v)\le 2/D$.
Set $T_i=\tr(Q^{2i})$. The square roots of the degrees form an
eigenvector for eigenvalue one, so $T_i\ge1$, while $T_0\le n$.

For real symmetric $B$ and $a+b=2j$ with $a,b$ nonnegative integers,
\[
            \tr(BQ^aBQ^b)\le \tr(B^2Q^{2j}).
\]
Indeed in an orthonormal eigenbasis of $Q$ the summands on the left
are $B_{uv}^2\lambda_u^a\lambda_v^b$. For $j>0$ bound the eigenvalue
product by $(a\lambda_u^{2j}+b\lambda_v^{2j})/(2j)$ and use symmetry.
The case $j=0$ is equality.

In the trace expansion for $T_i$, requiring the same colour $z$ at
two fixed positions gives weight $\tr(B_zQ^aB_zQ^b)$ for
$a+b=2i-2$. Summing the last bound over positions and colours shows
that repeated colours account for weight at most
$(2i)^2(2/D)T_{i-1}$. This is the normalized closed-walk argument of
\cite{JS,Wang}. If no rainbow closed walk has length in $[1,2k]$,
then $dT_i\le T_{i-1}$ for $1\le i\le k$, contradicting $d^k>n$.
A shortest nonempty closed segment of such a walk gives the desired
cycle, since a two-step return repeats a colour.
\end{proof}

\begin{lemma}\label{lem:pal}
Let $k\ge1$ be an integer and $s=4k$. Suppose $b,t,K$ are positive integers with $K\ge s$,
$(8K)^s<b$ and at most $tsK$ colours available. Set $u=t(s+1)s$.
If deleting any $ub$ or fewer base vertices and any $u$ or fewer colours
still leaves a rainbow cycle of length at most $2k$, there is a witness.
\end{lemma}
\begin{proof}
Choose $t(s+1)b$ such cycles with disjoint base sets and with each colour
used at most $b$ times. After $j$ cycles, forbid the at most $js$ used
bases and at most $js/b$ saturated colours. Both budgets suffice.
Regard the colour sets of the cycles as indexed palettes. After choosing $i<t$ disjoint palettes,
at most $isb$ cycles meet their union, including all chosen cycles.
At least $t(s+1)b-isb\ge(i+1)b$ cycles are available for extension. Since every choice of $i+1$ palettes arises
$i+1$ times, we obtain at least $b^t$ unordered choices of $t$ cycles.
Each palette union has size at most $ts$. Pad it to this size with
an initial segment of $ts$ new symbols. There are at most
$\binom{ts(K+1)}{ts}\le(8K)^{ts}<b^t$ outcomes.
Two different choices give the same union. Discard cycles common to
both. Every remaining colour appears once on each side, and each used
base has degree two in its unique cycle. At least one cycle remains
and the edges are distinct, as required.
\end{proof}

\subsection{Sampling with the two largest degrees}

Let $H$ have $m>0$ edges on $n$ vertices. Order the entries of every
edge by nonincreasing degree in $H$, breaking ties arbitrarily. Assign
each vertex independently to one of four parts uniformly. Keep edges
whose entries have the prescribed parts in order. For some assignment
at least $m/256$ edges remain. Sort them by the four dyadic intervals
$[d_i,2d_i)$ containing their original degrees. In a largest class
there are $m_0$ edges with
\begin{equation}\label{eq:bucket}
 m_0\ge \frac{m}{256(1+\log_2 n)^4},\qquad
 n\ge d_1\ge d_2\ge d_3\ge d_4\ge m_0/(2n).
\end{equation}
The number of active vertices in part $i$ is at most $4m/d_i$.
These degree scales remain fixed under all further restrictions.

\begin{lemma}\label{lem:threshold}
Let $b=\fl{n^\beta}$ for fixed $\beta>0$ and put
\[
 R=2\max(d_1,bd_3),\qquad C=m_0/R,\qquad
 \rho=d_1d_2/R^2,\qquad \lambda=m_0\rho.
\]
If $C\ge n^\alpha$ and $\lambda\ge n^{1+\alpha}$ for some fixed
$\alpha>0$, then $H$ has a witness for all sufficiently large $n$.
\end{lemma}
\begin{proof}
Select active vertices of parts $1,2$ independently with probabilities
$d_1/R,d_2/R$ respectively. These selected vertices are the colours.
Keep each edge of the class with both colours selected, using parts
$3,4$ as bases. Let $W$ be the number kept, $Z$ the number of selected
colours, $z_v$ the resulting degrees, and
\[
                 E=\sum_{\rm colours} z_v^2+b\sum_{\rm bases} z_v^2.
\]
We have
\begin{equation}\label{eq:energy}
 \E W=\lambda,\qquad
 \E(ZW)\le\lambda(8m/R+2),\qquad
 \E E\le 4\lambda(b+2R\rho).
\end{equation}
For the middle inequality condition on a surviving edge. For the last,
the diagonal terms contribute at most $4b\lambda$. At an incidence
with $v$ in part $i$, at most $2d_i$ other edges meet the chosen edge
there. Conditional on survival, such an edge survives with probability
$\rho/p_i$, where $p_i=d_i/R$ for colours and $p_i=1$ for bases.
This uses linearity and independence of the remaining selections.
Multiplying $2d_i/p_i$ by the weight of its part gives at most $2R$.

Take $A=\cl{(1+\log n)^6}$. Since $bC\le m_0/(2d_3)\le n$,
$CR\rho=\lambda$ and $m/m_0=O((1+\log n)^4)$, we obtain
\[
            \E\left[\frac{\lambda}2+\frac{ZW}{AC}
                           +\frac{CE}{A\lambda}\right]<\E W.
\]
Fix an outcome in which the expression on the left is less than $W$.
Then $W>\lambda/2$, $Z\le AC$ and $CE\le 2AW^2$.
Put
\[
 k=\cl{4/\alpha},\quad d=\fl{n^{\alpha/2}},\quad D=2d(2k)^2,\quad s=4k,
 \qquad U=32(s+1)sA,\quad K=64(s+1)A^2.
\]
For large $n$, $d^k>n$, $W>2Dn$, and $(8K)^s<b$ since $s$ is fixed.
With $t=\fl{C/U}$, $u=t(s+1)s$ we have $t\ge1$, $32uA\le C\le 2tU$
and $Z\le 2AtU=tsK$. Thus $16uE\le W^2$. Deleting up to $ub$ bases
and $u$ colours removes at most $\sqrt{2uE}\le W/2$ edges by weighted
Cauchy--Schwarz. Lemmas~\ref{lem:cycle} and~\ref{lem:pal} apply.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:degree}]
We may assume $0<\xi<1/4$ and that the hypergraph is nonempty,
taking $\Delta$ to be its actual maximum degree. Suppose
$m\ge n^{1+\xi}\sqrt{\Delta}$. Take $\beta=\xi/8$. For large $n$,
$C\ge m_0/(2b\Delta)\ge n^{\xi/2}$ by~\eqref{eq:bucket} and
$\Delta\le n$. If $R=2bd_3$, then $\lambda\ge m_0/(4b^2)$.
Otherwise $\lambda=m_0d_2/(4d_1)\ge m_0^2/(8n\Delta)$. Both bounds
are at least $n^{1+\xi/2}$ for large $n$. Lemma~\ref{lem:threshold}
applies with $\alpha=\xi/2$. The finitely many smaller orders are
covered by increasing $C_\xi$.
\end{proof}

\subsection{The information carried by two small parts}

For the rest of the proof we argue along a hypothetical sequence of
counterexamples to Theorem~\ref{thm:main} with $n\to\infty$. We use
the following convention. A family has \emph{exponent} $s$ if its
cardinality is $n^{s+o(1)}$. An upper exponent $s$ allows cardinality
at most $n^{s+o(1)}$, including zero. A count of cost $s$ has this
same upper bound. The errors in bounds with prescribed vertices or
sets are uniform in those choices. We may pass to subsequences to fix
one of finitely many cases and to take limits of finitely many bounded
logarithms to base $n$. We explicitly handle simultaneous bounds
when the number of sets under consideration is unbounded.

\begin{lemma}\label{lem:restrict}
Let a sequence of linear four-graphs without witnesses have vertex
count of upper exponent $h$ and maximum degree of upper exponent $D$.
Suppose that every edge contains at least two vertices from a fixed
set of upper exponent $b$, where $0\le b,D\le h$. The number of edges
has upper exponent
\[
                    \max\{h,(h+b+D)/2\}.
\]
\end{lemma}
\begin{proof}
If this fails, pass to a subsequence with edge exponent $\theta$
strictly above the stated maximum. The order $N$ tends to infinity.
Apply the selection in~\eqref{eq:bucket} on $N$ vertices. The selected
class still has exponent $\theta$. At least one of the two specified
vertices per edge is outside the first position. Consequently
$d_2\ge n^{\theta-b-o(1)}$ by counting incidences with the small set.
Take $b_{\rm sw}=\fl{N^\beta}$ in place of $b$ in
Lemma~\ref{lem:threshold}, with $\beta>0$ small. Then $C$ has lower
exponent at least $\theta-D-\beta h>0$, and $\lambda$ has lower exponent
at least
\[
                \min\{\theta-2\beta h,\,2\theta-b-D\}>h.
\]
These strict margins give $C\ge N^\alpha$ and
$\lambda\ge N^{1+\alpha}$ for some fixed $\alpha>0$. This contradicts
Lemma~\ref{lem:threshold}. The same argument, choosing a worst violating
subgraph along a subsequence, gives the bound uniformly over all
subgraphs with the displayed size and degree constraints.
\end{proof}

\begin{proposition}\label{prop:reduction}
In the following $d_i$ denote exponents of degrees in the three
low parts. Set
\[
             a=.481,\qquad M=1+a=1.481 .
\]
A sequence of counterexamples has, after passing to a subsequence,
four-partite subfamilies $H$ of exponent $M$ with parts
$X,V_1,V_2,V_3$. Their active vertex counts have exponents
$x,u_1,u_2,u_3$, and their maximum degrees in these parts have
upper exponents $M-x,d_1,d_2,d_3$, respectively, where
\begin{equation}\label{eq:profile}
   a\le x\le 1-a,\qquad
   a\le d_i\le\min(x,1-x)\le .5,\qquad u_i=M-d_i .
\end{equation}
\end{proposition}
\begin{proof}
Truncate each counterexample at $\cl{n^M}$ edges before taking degrees.
Apply~\eqref{eq:bucket} to obtain a class of exponent $M$. Call the four dyadic lower endpoints
$D_0,D_1,D_2,D_3$ in decreasing order. Take limits of their logarithms
to base $n$ and denote them by $M-x,d_1,d_2,d_3$. Each is between
$a$ and $1$. The exponents of the numbers of active vertices follow
by dividing the number of retained edges by the upper degree bounds
for lower estimates, and using the original incidence bounds for
upper estimates.

Linearity gives $|H|\le |X||V_i|$, so $d_i\le x$. If $x+d_1>1$,
then in Lemma~\ref{lem:threshold} the lower exponents for $C$ and
$\lambda$ are at least $x-\beta$ and
$\min\{M-2\beta,x+d_1\}$, respectively. Taking $\beta$ small would give
a witness. Thus $x+d_i\le1$ for every $i$, proving~\eqref{eq:profile}.
\end{proof}

We call the vertex of an edge in $X$ its \emph{high} vertex and the
others its \emph{low} vertices. These names continue to refer to the
same parts in all restrictions. In particular, the high vertex need
not have largest degree after a restriction. The elementary recovery
rule used throughout is that two specified vertices in different parts
determine at most one edge.

\section{From rows to a witness}\label{sec:packets}

We first state the tool that will be used last. A vertex of degree
one in a block is represented by a change of membership in a set.
A vertex of degree two is represented by a marker on the step.
The two kinds of vertices must be controlled separately. The proof
of the walk criterion occupies Section~\ref{sec:walk}.

Let $G$ be a finite loopless undirected multigraph whose vertices, called
\emph{states}, each carry a subset of a finite set $\Omega$. We use the index of a state
also for its subset in set operations. Distinct indices may carry the
same subset. Every edge $e$
also has a nonempty set $I_e$ of \emph{markers} in a finite set
$\Lambda$ disjoint from $\Omega$. Write $u\to v$ for an oriented edge,
counting multiplicities. This step inserts $v\setminus u$ and removes
$u\setminus v$. All sums over oriented edges include both orientations
unless a restriction is indicated.

\begin{theorem}\label{thm:walk}
Fix an integer $k\ge1$ and constants $C>0$, $\gamma>0$ and
$0\le\zeta<\gamma/(1000(k+1))$. For all sufficiently large $n$ the
following holds. Let $1\le t\le n$,
$\log |V(G)|\le Ct\log n$, and
$|I_e|,|u\sym v|\le k$ on each edge $e=uv$. Let the average degree
be $D>0$, and set
\[
               L=\frac{D}{t}n^{-\gamma},\qquad
               J=\frac{D}{t}n^\zeta .
\]
Assume that at every $u$ the outgoing edges satisfy the three bounds
\begin{align}
 \#\{u\to v:(v\setminus u)\cap w\ne\varnothing\}&\le L
                              &&\text{for every state }w, \label{eq:ins}\\
 \#\{u\to v:c\in I_e\}&\le L &&(c\in\Lambda),\label{eq:marker}\\
 \#\{u\to v:c\in u\setminus v\}&\le J &&(c\in\Omega).\label{eq:rem}
\end{align}
There is a positive-length closed walk with pairwise disjoint marker
sets along its steps, such that each element of $\Omega$ changes
membership either zero or two times.
\end{theorem}

The aggregate insertion bound~\eqref{eq:ins} implies a bound $L$ on
inserting any single element $c$. Indeed one can fix any state
containing $c$, and there is nothing to prove if no such state exists.
The aggregate form will also be used directly.

\subsection{Rows and packets}

Work in the four-partite family of Proposition~\ref{prop:reduction}.
A \emph{row} consists of a centre $e_0$ and leaves $e_i$ for $i$ in
a fixed set $D\subseteq\{1,2,3\}$ of size two or three. Each leaf
meets the centre in its vertex of $V_i$, and distinct leaves are
disjoint. Call the row a \emph{star} if $|D|=3$ and a \emph{fork}
if $|D|=2$. A fork is said to be centred at the missing index.
The high vertices on these edges are distinct. We call their positions
$0$ and $i\in D$ the \emph{slots} of the row.

Write $v_i$ for the vertex of $e_0$ in $V_i$, and $z_{ij}$ for the
vertex of $e_i$ in $V_j$ when $i\in D$, $j\ne i$. The low positions are
the three $v_i$ and the displayed $z_{ij}$. The \emph{internal} low
positions are the $v_i$ with $i\in D$. All other low positions are
\emph{exterior}. The internal low vertices occur twice and the exterior
ones once. Figure~\ref{fig:rows} shows both shapes.

\begin{figure}[ht]
\centering
\small
\begin{tabular}{@{}ccccc@{}}
\multicolumn{5}{c}{Star}\\[2pt]
\toprule
&$X$&$V_1$&$V_2$&$V_3$\\
\midrule
$e_0$&$x_0$&$v_1$&$v_2$&$v_3$\\
$e_1$&$x_1$&$v_1$&$\mathbf z_{12}$&$z_{13}$\\
$e_2$&$x_2$&$z_{21}$&$v_2$&$\mathbf z_{23}$\\
$e_3$&$x_3$&$\mathbf z_{31}$&$z_{32}$&$v_3$\\
\bottomrule
\end{tabular}
\qquad\qquad
\begin{tabular}{@{}ccccc@{}}
\multicolumn{5}{c}{Fork centred at $3$}\\[2pt]
\toprule
&$X$&$V_1$&$V_2$&$V_3$\\
\midrule
$e_0$&$x_0$&$v_1$&$v_2$&$\mathbf v_3$\\
$e_1$&$x_1$&$v_1$&$z_{12}$&$\mathbf z_{13}$\\
$e_2$&$x_2$&$z_{21}$&$v_2$&$\mathbf z_{23}$\\
\bottomrule
\end{tabular}
\caption{Each line is one original edge. Bold entries show the old
positions for one choice of sign. On the right the three bold positions
form one packet. The slot values $x_i$ are paired later.}
\label{fig:rows}
\end{figure}

Let $\cR$ be a family of rows of one shape of exponent $h$.
Require that distinct low positions have disjoint sets of possible
values across $\cR$. We obtain this separation by a finite colouring.
Partition the exterior positions into \emph{packets} of size at most
three. Give each packet one of two signs, with both signs used. At a
row of sign $b$ the packets of sign $b$ are called \emph{old} and
the remaining ones \emph{new}. A packet value, also called a word,
is the set of actual vertices in its positions. Separation recovers
each position from the set. The \emph{pool} $\cU_p$ consists of all
words of packet $p$ occurring on the rows in $\cR$. Fix a parameter
$\tau$ and put
\[
 r_p=\log_n|\cU_p|,\qquad
 q(A)=\sum_{p\in A}(r_p-\tau),\qquad \kappa=.0001 .
\]
Here $A$ is a set of packets. The notation $r_p$ can refer to its
limit in exponent calculations, after passing to a subsequence.
A \emph{prescription} on $A$ fixes one word of each of its packets.

We shall construct rows with the following properties.
\begin{enumerate}
\item[(P)] We have $.287\le\tau\le .4808$ and $.8\le r_p\le3+o(1)$.
For any vertex $z$ at most $n^{r_p-.8+o(1)}$ words of $\cU_p$
contain $z$.
\item[(A)] For either sign, prescribe an arbitrary set $A$ of old
packets, of cost $q=q(A)$. The following upper exponents apply to
the number of rows satisfying the prescriptions and the indicated
extra requirement.
\begin{equation}\label{eq:anchor}
\begin{array}{ll}
 A\ne\varnothing,\ \text{no extra requirement} & h-q-\tau,\\
 \text{one specified internal low or high value}
     & h-q-\tau-\kappa,\\
 \text{one specified new exterior value}
     & h-q-2\tau-\kappa .
\end{array}
\end{equation}
The last two lines allow $A=\varnothing$. An extra value is specified
at one position, even when it belongs to a larger packet. The
extra $\tau$ in the last line will pay for summing over the entries
of a whole state in~\eqref{eq:ins}.
\end{enumerate}

\subsection{Blocks and their distribution}

A \emph{block} is a list of $2m$ rows from $\cR$ with pairwise disjoint
low vertex sets, in which every used high vertex occurs exactly twice
among the slots. Here $m\ge1$ is bounded by an absolute constant.
The signs are fixed by row index, $m$ of each sign. We also use the opposite
orientation of the block, obtained by reversing all signs. In either
orientation each packet gives exactly $m$ old words and $m$ new ones.
Write $I$ for the set of all high vertices and internal low vertices
of a block. The original edges in a block are distinct, since their
low vertices distinguish rows and the edges within a row are distinct.
In their union every vertex of $I$ has degree two and every exterior
vertex has degree one.

\begin{enumerate}
\item[(B)] There is a probability law on blocks, the same for both
orientations, with the following property. For either orientation
choose an anchor row index $a$ and an arbitrary set $Y\subseteq\cR$.
At every other row $i$ prescribe a set $A_i$ of old packets.
The probability that the anchor belongs to $Y$ and all prescriptions
hold is at most
\begin{equation}\label{eq:cylinder}
     |Y|\,n^{-h-\sum_{i\ne a}q(A_i)+o(1)}.
\end{equation}
The error is uniform, including for $Y$ depending on the prescriptions.
\end{enumerate}

\begin{proposition}\label{prop:states}
Properties \textup{(P)}, \textup{(A)} and \textup{(B)} imply the
existence of a witness for large $n$.
\end{proposition}

We explain the cost $r_p-\tau$ before proving the proposition. In a
random matching of $\lfloor n^\tau\rfloor$ words, a fixed word appears
with probability of order $n^{\tau-r_p}$. When we condition on some
words already being present, each coincident prescription can restore a
factor $n^{r_p-\tau}$. Estimate~\eqref{eq:cylinder} will pay for all
such coincidences away from one row. At that row we use~\eqref{eq:anchor}.

\subsection{Switching in one pool}

Put $t=\lfloor n^\tau\rfloor$. A matching in a pool is a collection
of pairwise disjoint words. For a pool of size $M_0$, let $K$ bound
the number of words meeting any one word, including itself. By (P)
we have $tK=o(M_0)$, since every word has at most three vertices.
In particular a $t$-matching exists by greedy choice. For two fixed
matchings $P,Q$ of $m$ words each, with $P\cup Q$ a matching of
$2m$ words, write $E(P,Q)$ for the event that a uniform $t$-matching
contains $P$ and has no vertex in common with $Q$.

\begin{lemma}\label{lem:switching}
Uniformly for such $P,Q$ and another such pair $P',Q'$,
\begin{align*}
  \Prb(E(P,Q))&\gg_m(t/M_0)^m,\\
  \Prb(E(P',Q')\mid E(P,Q))&\ll_m(t/M_0)^{m-|P'\cap P|}.
\end{align*}
\end{lemma}
\begin{proof}
Let $\cF(R)$ be the family of $t$-matchings containing $R$.
For $u\notin R$, switching out $u$ in a member of $\cF(R\cup\{u\})$
has at least $M_0-tK\ge M_0/2$ choices of a completely disjoint
replacement. Each image in $\cF(R)$ has at most $t$ preimages with
the switch recorded. Hence
\[
                |\cF(R\cup\{u\})|\le (2t/M_0)|\cF(R)|.
\]
In particular a set of at most $mK$ forbidden words outside $R$
eliminates at most an $o(1)$ fraction of $\cF(R)$, by a union bound.

If $u$ is disjoint from $R$ and $|R|\le m$, at least half the members
of $\cF(R)$ avoid all words meeting $u$. In each, replace any of
at least $t-m\ge t/2$ words outside $R$ by $u$. The result and the
discarded word determine the original matching. Thus
$|\cF(R\cup\{u\})|\ge (t/(4M_0))|\cF(R)|$.
Iterate this lower bound for $P$ and exclude words meeting $Q$.
For the conditional upper bound, the denominator has at least
$|\cF(P)|/2$ members. Apply the upper switch successively to the
words in $P'\setminus P$, ignoring all avoidance requirements in
the numerator. This also covers incompatible prescriptions.
\end{proof}

\subsection{The graph of matchings}

\begin{proof}[Proof of Proposition~\ref{prop:states}]
Make a finite list of blocks with repetitions, preserving (B) up to
a factor of two. Indeed if the support size is $s$ and a block has
weight $w$, include $\lfloor 2sw\rfloor$ copies. The total number
of copies is at least $s$. Let $\cB$ index both orientations of all
these copies. A state is a choice of one $t$-matching in each pool,
and its set of coordinates consists of the actual vertices in the
chosen words. Distinct state indices can have the same set of
coordinates. The order of this state space is at most
$\prod_p|\cU_p|^t=n^{O(t)}$. Its coordinate sets have size $O(t)$.

For $B\in\cB$ let $P_p(B),Q_p(B)$ be its old and new words in pool $p$.
An arrow indexed by $B$ leaves a state if the event
$E(P_p(B),Q_p(B))$ holds there in every pool. In that case replace
$P_p(B)$ by $Q_p(B)$ simultaneously for all $p$. The resulting
state permits the opposite orientation, which undoes the change.
The absence of intersections with the new words is imposed even on
the old words. The words retained by the switch are disjoint from
the deleted ones by the matching condition. Since different packets
have disjoint alphabets, the removed and inserted coordinates are
exactly the old and new exterior vertices, respectively. There are
no loops. Pairing each arrow with its reverse gives an undirected
multigraph with marker sets $I_B$. The markers are disjoint from all
state coordinates by separation of the low positions and the choice
of $X$.

Write $E_B$ for the event that $B$ acts at a uniform state. The
matchings in a uniform state are independent. Put
\[
     Q_0=m\sum_p(r_p-\tau),\qquad D_0=|\cB|\,n^{-Q_0}.
\]
By Lemma~\ref{lem:switching}, $\Prb(E_B)\gg n^{-Q_0}$, so the average
degree is at least a constant times $D_0$. Moreover
\begin{equation}\label{eq:reward}
 \Prb(E_{B'}\mid E_B)\ll n^{-Q_0+R(B,B')},\qquad
 R(B,B')=\sum_p |P_p(B)\cap P_p(B')|(r_p-\tau).
\end{equation}
The constants depend only on the bounds on the block size and number
of packets.

\paragraph{The conditional first moment.}
Give each vertex of a block one of three tags according to whether
it is removed, inserted or internal.
Fix $B$ and a tagged vertex $(z,\ell)$ in $B$. Given $E_B$,
the expected number of arrows out of the same state using $(z,\ell)$
is at most
\begin{equation}\label{eq:moment}
  D_0\,n^{-\pi_\ell+o(1)},\qquad
  \pi_{\rm rem}=\tau,\quad \pi_{\rm ins}=2\tau+\kappa,\quad
  \pi_{\rm int}=\tau+\kappa .
\end{equation}
To see this, sum~\eqref{eq:reward} over $B'$ using $(z,\ell)$
that can act at some common state with $B$. Fix the orientation of
$B'$ and a position for the specified vertex in a row $a$ of $B'$.
At each row $i$ of $B'$, for each old packet, record whether its word
equals an old word of $B$ in the same pool, and, if so, at which
row of $B$. This has a bounded number of patterns. The recorded
coincidences prescribe precisely a set $A_i$ of old packets, and
\[
                   R(B,B')=\sum_i q(A_i)
\]
because the old words within a pool are all distinct in either block.

For a removed vertex, the word of $B'$ containing $z$ is in the same
pool as the word of $B$ containing $z$. The two words must be equal,
since they occur together in a matching at a common source. Thus
$A_a$ is nonempty in this case. In all three cases the anchor estimate
\eqref{eq:anchor} gives at most $n^{h-q(A_a)-\pi_\ell+o(1)}$
possible rows at $a$. Take this set for $Y$ in~\eqref{eq:cylinder}.
The number of indices $B'$ with the pattern is at most
\[
            |\cB|\,n^{-R(B,B')-\pi_\ell+o(1)} .
\]
This cancels the full reward in~\eqref{eq:reward} and proves
\eqref{eq:moment}. In particular the word constraint for a removal
is obtained before we bound the number of competing indices.

\paragraph{Simultaneous deletion.}
Choose a fixed integer $k$ bounding the number of vertices of any
block. Fix $\gamma=10^{-5}$ and $\zeta=\gamma/(2000(k+1))$.
Choose $0<\nu<\zeta/2$. Delete any arrow for which some tagged
vertex on it is used by more than
$D_0 n^{-\pi_\ell+\nu}$ outgoing arrows from its source. Also
delete the reverse of every such arrow. Conditional on a fixed $B$
acting, the fraction of its sources violating a threshold is $o(1)$
by Markov's inequality, \eqref{eq:moment} and a union bound over at
most $k$ tags. Summing with the actual numbers of sources of the
different indices, then using reversibility, shows that $o(1)$ of
all arrows are deleted. The surviving average degree $D$ still
satisfies $D\gg D_0$.

One may also remove states of current degree below one quarter of
this last average until none remain. This leaves at least half the
arrows. Use $D$ for the average in the remaining graph, still
$\gg D_0$. The removal and marker thresholds imply~\eqref{eq:rem}
and~\eqref{eq:marker} with time parameter $n^\tau$ in
Theorem~\ref{thm:walk}. For~\eqref{eq:ins}, summing the insertion
threshold over the $O(n^\tau)$ coordinates of any one state gives
\[
           O(D_0 n^{-\tau-\kappa+\nu})\le D n^{-\tau-\gamma}.
\]
All constants in the order and size estimates are fixed before taking
$n$ large. Apply Theorem~\ref{thm:walk}.

\paragraph{Exact degrees.}
Take the union of the blocks along the resulting closed walk.
Every original edge contains a high vertex, which is a marker in
any block containing that edge. Hence the disjointness of the marker
sets makes the edge sets of the blocks pairwise disjoint, including
when the list allows repetitions. Every marker has degree two in its
unique block. Each exterior vertex contributes one incidence per
change of membership, and the walk gives exactly two changes for
each such vertex used. The walk has positive length, giving a nonempty
witness.
\end{proof}

\section{Pairing the high vertices}\label{sec:wiring}

We now reduce the distributional requirement (B) to counts involving
at most two rows. The following lemma is useful because the exponent
loss at the anchor is zero. This will let us choose the scale of the
errors in the state graph after we know the length of the first walk.

\subsection{A bridge lemma}

Let $\cC$ be the edge set of a bipartite multigraph without isolated
vertices, with sides $U_0,U_1$. Parallel edges have separate indices.
Traversing an edge $e$ from side $b$ emits a set $S_b(e)$ of symbols
from a finite alphabet. Write $\cC(v)$ for the edges incident with $v$.
A cyclic walk is \emph{clean} if the sets emitted at different steps
are pairwise disjoint.

\begin{lemma}[Reversible bridge]\label{lem:bridge}
There is an absolute integer $B_*$ such that the following holds for
all sufficiently large $n$. Suppose $\cC$ is nonempty, $|S_b(e)|\le32$,
and for each $v\in U_b$ and symbol $z$,
\begin{equation}\label{eq:hit}
 |\cC(v)|\ge n^{-10}|\cC|,\qquad
 |\{e\in\cC(v):z\in S_b(e)\}|\le n^{-1/100}|\cC(v)|.
\end{equation}
For some $1\le L\le B_*$ there is a law on clean closed walks of
length $2L$ starting in $U_0$ with the following property. Choose a
position $a$ and any $Y\subseteq\cC$, and a set $Z$ of other positions.
For $i\in Z$ choose $F_i\subseteq\cC$ and a real $q_i$ such that
\[
           |F_i\cap\cC(v)|\le n^{-q_i-1/200}|\cC(v)|
             \quad\text{at every vertex on either side}.
\]
Then the edges $e_i$ of the walk satisfy
\begin{equation}\label{eq:bridge}
 \Prb(e_a\in Y,\ e_i\in F_i\text{ for }i\in Z)
       \le 4\,\frac{|Y|}{|\cC|}\prod_{i\in Z} n^{-q_i}.
\end{equation}
\end{lemma}

We give the proof in Section~\ref{sec:bridge}. The lemma allows us to
test any one edge by a set whose conditional probabilities at particular
vertices may be large. Every other tested edge must have a small
conditional probability in both directions.

\subsection{The column tests}

Edges of the multigraph will be called \emph{columns}. Each endpoint
is an ordered pair of high vertices, in a separate copy of $X^2$ for
each side. We identify corresponding components of the pair on
successive columns when they use this endpoint. Each occurrence of a
pair accounts for two high vertices, each on two rows.
In a star column there is one row and we partition its four slots into
two ordered pairs once and for all. In a fork column we take an
ordered pair of rows sharing a high vertex in a designated slot $v$,
called the vertical slot. The other two slots are designated left and
right in the same order on each row. The two left values give one
endpoint, the two right values the other. See Figure~\ref{fig:column}.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(364,90)
\put(56,71){\makebox(0,0){\small Star}}
\put(56,35){\circle{22}}
\put(56,35){\makebox(0,0){$r$}}
\put(8,40){\line(1,0){38}}
\put(8,30){\line(1,0){38}}
\put(66,40){\line(1,0){38}}
\put(66,30){\line(1,0){38}}
\put(26,49){\makebox(0,0){\small $x_0$}}
\put(26,20){\makebox(0,0){\small $x_1$}}
\put(86,49){\makebox(0,0){\small $x_2$}}
\put(86,20){\makebox(0,0){\small $x_3$}}
\put(241,81){\makebox(0,0){\small Two successive fork columns}}
\put(190,56){\circle{22}}
\put(190,56){\makebox(0,0){$r$}}
\put(190,15){\circle{22}}
\put(190,15){\makebox(0,0){$s$}}
\put(293,56){\circle{22}}
\put(293,56){\makebox(0,0){$r'$}}
\put(293,15){\circle{22}}
\put(293,15){\makebox(0,0){$s'$}}
\put(190,26){\line(0,1){19}}
\put(293,26){\line(0,1){19}}
\put(183,35){\makebox(0,0)[r]{\small $w$}}
\put(300,35){\makebox(0,0)[l]{\small $w'$}}
\put(142,56){\line(1,0){37}}
\put(142,15){\line(1,0){37}}
\put(201,56){\line(1,0){81}}
\put(201,15){\line(1,0){81}}
\put(304,56){\line(1,0){37}}
\put(304,15){\line(1,0){37}}
\put(241,64){\makebox(0,0){\small $x$}}
\put(241,23){\makebox(0,0){\small $y$}}
\end{picture}
\caption{Circles represent rows, and each line carries one high vertex.
In the fork diagram $w$ and $w'$ are distinct values of the vertical
slot. The ordered pair $(x,y)$ at
the common endpoint identifies two further slots across the columns.}
\label{fig:column}
\end{figure}

In the star case alternate the two signs along the walk. For forks
take opposite signs on the two rows in each column, constant within
each horizontal layer. Both constructions give equal counts of both
signs. The two orientations reverse all signs without changing the
columns.

We state sufficient estimates on $\cR$ for (B). All counts below
are upper exponents and apply in either orientation. Put $\rho=.005$.
Assume
\begin{equation}\label{eq:heights}
 \begin{array}{ll}
      2.8855\le h\le 2.981 &\text{for stars},\\
      2.3275\le h\le 2.481 &\text{for forks}.
 \end{array}
\end{equation}
Assume that fixing any one high value costs at most $h-x$ for the row
count. For a star with two given highs, fixing a further high or
a low leaves at most $M$ or $2x$, respectively. For a fork the same
two bounds apply after fixing just one high.

\begin{enumerate}
\item[(S)] For a star with either endpoint specified and a nonempty
old prescription of cost $q$, the count is at most $h-2x-q-\rho$.
\item[(F)] For a fork with the vertical high specified and a nonempty
old prescription of cost $q$, the count is at most $h-x-q-\rho$.
For an ordered pair of oppositely signed forks with common vertical
high and either horizontal endpoint specified, prescribe old packets
on the two rows, with total cost $q$ and at least one prescribed packet.
The count of pairs is at most $2h-3x-q-\rho$.
\end{enumerate}

\begin{lemma}\label{lem:wiring}
Subject to the preceding size and high-value bounds, \textup{(S)} for
stars or \textup{(F)} for forks gives \textup{(B)}.
\end{lemma}
\begin{proof}
The full set of star columns has exponent $h$. For forks let $a_z$
count rows of vertical high $z$. The number of columns before any
deletions is $\sum_z a_z^2$, of exponent $2h-x$ by Cauchy--Schwarz,
$|X|=n^{x+o(1)}$ and $\max_z a_z\le n^{h-x+o(1)}$.
Discard columns with a common low vertex or another high coincidence
between the two rows. Given the first row, the vertical high is fixed.
One further prescribed low or high on its partner leaves at most
$2x$ or $M$ in the exponent. Both are strictly smaller than
$h-x\ge 2.3275-.519$. Only a vanishing fraction of columns is lost.

Write $H_0=h$ for stars and $H_0=2h-x$ for forks. If there are $m_0$
columns at this point, repeatedly remove vertices of either side of
degree less than $m_0/(4|X|^2)$ together with their incident columns,
discarding isolates. At most $m_0/2$ columns are lost. The remaining
multigraph has edge exponent $H_0$ and all its degrees have lower
exponent $H_0-2x$. In particular the first bound
in~\eqref{eq:hit} holds.

A traversal emits all the low vertices of the column, the vertical
high if present, and the two high vertices on the outgoing side.
There are fewer than $32$ symbols. Fix the incoming pair. For stars,
requiring a specified low or outgoing high leaves at most $2x$ or
$M$ in the exponent, compared with
$h-2x\ge2.8855-1.038$. For forks, fixing a vertical or outgoing high
leaves at most $2M$. In the latter case fill its own row with two
known highs, then its partner with the vertical and the incoming high
known. Fixing a low leaves at most $2x+M$ by the same order of
choices. Here $2h-3x\ge3.098>2M+.13$. Summing over the bounded
number of possible positions proves the second bound
in~\eqref{eq:hit} for both directions.

Use Lemma~\ref{lem:bridge}. On a clean walk every low vertex occurs
in a single row. Each horizontal pair is emitted once and used on
two incident columns, including across the closing step. The vertical
high of each fork column is emitted once and used on both its rows.
All the high vertices just counted are distinct between emissions
and within each emission. Thus the walk defines a block.

For the anchor column of stars a restriction to $Y$ gives at most
$|Y|$ choices. For forks it gives at most
$|Y|n^{h-x-q'+o(1)}$, where $q'$ is the cost at its partner, by (F)
if the partner is tested and the one-high bound otherwise.
Dividing by the number of columns gives
$|Y|n^{-h-q'+o(1)}$ in both cases, with $q'=0$ for stars.
At each other tested column of total cost $q_i$,
(S) or (F) and the minimum degree bound give conditional fraction
at most $n^{-q_i-\rho+o(1)}$ at either side. In~\eqref{eq:bridge}
use $q_i$ reduced by the uniform error in this exponent.
There are at most $2B_*$ steps, so the total error remains $o(1)$.
This proves~\eqref{eq:cylinder}, including the case in which only
the anchor column is tested.
\end{proof}

\section{Selecting rectangles and groups}\label{sec:peel}

We return to the four-partite family $H$ of
Proposition~\ref{prop:reduction}. In this section we select many
stars with bounds on the number of possible centres after two low
values are specified. When such a bound fails, a small product of
two sets contains many edges. Recording these products will instead
give small supports for certain packets.

\subsection{Centre counts and the list of tests}

At each low vertex in $V_i$ partition the incident edges into groups.
For nonnegative parameters $\sigma_i$ we maintain the upper exponents
\begin{equation}\label{eq:groups}
 \sigma_i\quad\text{for the number of groups at a vertex},\qquad
 g_i=d_i-\sigma_i\quad\text{for the size of a group}.
\end{equation}
Initially all $\sigma_i=0$ and there is just one group at each
active vertex. Subsequent choices refine the partitions. A leaf and
its centre will always be chosen from the same group at their common
low vertex.

For indices $i\ne j$ and $k\ne j$ a test $(i,j,k)$ asks how many
different centres $e_0$ can occur in our stars with
\[
                         v_i=v,\qquad z_{jk}=z
\]
for specified $v\in V_i$, $z\in V_k$. We say there is a
\emph{gain} $G$ if their number is at most $n^{d_i-G+o(1)}$ uniformly
in $v,z$. The count concerns distinct centre edges. Given a centre
and $z$ the leaf $e_j$ is determined by linearity. The test is a
\emph{same-part test} if $k=i$, written $i\gets j$, and a
\emph{third-part test} otherwise.

Set $T=.0385$. The list of tests offered in a round depends on the
same-part tests for which we have already retained dense rectangles.
We call the corresponding unordered pairs dense, and remember the
direction used in each.
\begin{itemize}
\item With no dense pair, offer all six same-part tests at gain $T$.
When a first one becomes dense call it $A\gets B$, and call the
remaining index $C$. Increase $\sigma_A$ to $T$.
\item With one dense pair, offer $C\gets A$ at gain $2T$, and
$C\gets B$ and $B\gets C$ at gain $T$. A second dense pair increases
the parameter at its target by its offered gain. No further same-part
test is then offered.
\item In every round offer all third-part tests that have not yet
been settled by dense rectangles. Their gain is $U=.194$ with zero
or one dense pair and $U=.150$ with two.
\end{itemize}
Thus $\max_i\sigma_i\le 2T$ and $\sum_i\sigma_i\le3T$.
In each offered same-part test $i\gets j$, before a dense choice,
\begin{equation}\label{eq:special}
                  \sigma_i=0,\qquad G-\sigma_j=T .
\end{equation}

\begin{proposition}\label{prop:peel}
After restriction to a subfamily of exponent $M$ with partitions
satisfying~\eqref{eq:groups}, there is a family of stars of exponent
$M+\sum_i g_i$ respecting the groups and with separated low positions.
At termination the following hold.
\begin{enumerate}
\item All third-part gains $U$ hold. With zero or one dense pair the
same-part gains on the final list hold.
\item For each dense pair $i\gets j$ selected at gain $G$, the support
of $(z_{ij},z_{ji})$ has upper exponent $M+G$. Given $v_i$ and its
centre group, the number of possible $z_{ji}$ has upper exponent
$d_j+T$. Given $v_j$ and its centre group, the number of possible
$z_{ij}$ has upper exponent $d_i$.
\end{enumerate}
\end{proposition}

\subsection{One round}

Choose a positive $\varepsilon=\varepsilon(n)\to0$ so slowly that
$\varepsilon\log n\to\infty$ and the errors in the current size,
width and degree exponents are $o(\varepsilon)$. The choice is
renewed after each dense round. At most eight such rounds will be
needed, so the errors still tend to zero.

For each offered test $(i,j,k)$ at gain $G$ start a separate trial on
the entire current family. Regard each edge as joining its
\emph{key} in part $j$, consisting of its vertex and its group there,
to its vertex in $V_k$. This projection is simple by linearity. A
rectangle consists of a set of keys and a set of vertices in $V_k$,
with sizes at most
\[
          n^{d_i+\varepsilon/20},\qquad
          n^{g_j+G+\varepsilon/20},
\]
respectively. Several keys at the same physical vertex are allowed.
While some rectangle contains at least $n^{d_i+g_j-\varepsilon}$
remaining edges, record it and remove all its remaining edges.
Rectangles within a trial receive disjoint sets of edges, even when
their sides overlap.

If any trial removes at least $1/24$ of the current edges, choose
one such trial and keep its recorded edges subject to the trims below.
If it is a same-part trial, update the list as above. If it is a
third-part trial, mark this particular ordered test as settled.
Restart the procedure on the retained family. There are six
third-part tests and at most two dense same-part choices.

When no trial removes the indicated fraction, intersect the final
residues of all the trials and stop. The intersection has at least
half the current edges, as there are at most twelve trials. In this
last round we call each offered test sparse. If the list is empty
we simply keep the current family. We may pass to a subsequence with
a fixed sequence of choices. The details of the trims and the use of
the sparse residues follow.

\subsection{Trimming dense rectangles}

For a recorded rectangle put $\theta=d_i+g_j$, using the parameters
before the update. Its edge count is between
$n^{\theta-\varepsilon}$ and $n^{\theta+\varepsilon/20+o(\varepsilon)}$
by the key bound. Remove edges at keys of initial rectangle degree
below $n^{g_j-2\varepsilon}$ or at vertices of $V_k$ of initial
rectangle degree below $n^{d_i-G-2\varepsilon}$. Each removal costs at
most $n^{\theta-39\varepsilon/20}$ by the opposite choices of side
sizes and thresholds. Consequently a fixed key is incident in the
trimmed family to at most $n^{o(1)}$ different rectangles of this trial.
A fixed vertex of $V_k$ is incident to at most
\begin{equation}\label{eq:incidence}
                           n^{d_k-d_i+G+o(1)}
\end{equation}
rectangles. Indeed the initial degrees that certified its retention
sum to at most its original degree, by edge disjointness. The same
reasoning applies to a key with the original group bound.
Refine each group in part $j$ by the rectangle indices at no change
in $\sigma_j$.

\paragraph{Same-part trial.}
Here $k=i$. Refine the groups in part $i$ by the rectangle indices,
increase $\sigma_i$ by $G$, and split each resulting group into
pieces of size at most $\cl{n^{d_i-\sigma_i}}$ using the new
$\sigma_i$. By~\eqref{eq:special} and~\eqref{eq:incidence} the number
of pieces at any vertex is bounded by the new group count. Indeed
rounding costs at most the number of nonempty intersections, and
the other contribution is bounded by the total degree divided by the
piece size.

For every future star, its centre and its two leaves $i,j$ use
the same rectangle of this trial, since the groups in both parts
record its index. There are at most $n^{M-d_i-g_j+o(1)}$ indices.
In one rectangle the possible values of $z_{ij}$ lie among the
part-$j$ vertices of the keys, and the possible values of $z_{ji}$
lie on the part-$i$ side. Their upper exponents are $d_i$ and
$g_j+G=d_j+T$ respectively, the latter equality using the old
$\sigma_j$ in~\eqref{eq:special}. Summing the products of the
side sizes proves the support bound $M+G$. Each specified centre
group at either of these vertices determines the rectangle. This
proves both conditional width bounds in Proposition~\ref{prop:peel}.

\paragraph{Third-part trial.}
Now $i,j,k$ are distinct and $G=U$. We need an additional trim to
bound the degree at a vertex in the unused part $V_i$. Put
\[
 b=\begin{cases}
 .4425&\text{with at most one dense pair},\\
 .404&\text{with two dense pairs},
 \end{cases}
 \qquad v_*=x-b+.002 .
\]
Discard all edges in the rectangle at vertices of $V_i$ whose
initial rectangle degree exceeds $n^{v_*}$. We claim that the loss
is $o(1)$ of its edges, uniformly over the rectangles.

Otherwise, along a subsequence a discarded family in a single
rectangle has exponent $\theta$. It is supported on upper exponent
\[
             H_*=\max\{x,d_i,g_j+U,\theta-v_*\}=\theta-v_* .
\]
Indeed there are at most $n^{\theta-v_*+o(1)}$ offending vertices.
Also $g_j\ge b$, $\theta\ge .885$, $v_*\le .117$ and $g_j+U\le .694$.
Every edge meets $X$ and the part-$j$ side, together of upper exponent
$x$ since $d_i\le x$. Its maximum degree has upper exponent
$D_*=\max(d_i,d_j)$. For parts $i,j$ use the global degrees.
For the other two parts use the distinct physical neighbours in
part $j$. In particular this argument allows several keys at a vertex.
Now
\[
       \theta-D_*=\min(d_i,d_j)-\sigma_j\ge a-\sigma_j\ge b .
\]
Thus $H_*<\theta$ and
$H_*+x+D_*\le 2\theta-.002$. Lemma~\ref{lem:restrict} contradicts
the size of the discarded family. This proves the uniform claim.

Given $v_i$ and $z_{jk}$, the centre and leaf $j$ must use the
same rectangle at their shared key. By~\eqref{eq:incidence} and the
additional trim the number of centres has upper exponent
$v_*+d_k-d_i+U$. This is strictly less than $d_i-U$, since
\[
 2d_i-d_k-x+b-.002-2U\ge 2a-1+b-.002-2U>0
\]
in both regimes. This uses $d_k+x\le1$. The gain persists through
all later restrictions and refinements, and the requested $U$ can
only decrease. No refinement in part $k$ is needed.

All trims together lose a vanishing fraction of the recorded edges.
Thus a dense round retains a family of exponent $M$ with the required
group bounds.

\subsection{Sparse exclusions and star counting}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:peel}]
Use the intersection of the residues in the last round. For a sparse
test $(i,j,k)$ and $v\in V_i$, list the keys in part $j$ of centres
containing $v$. Each physical neighbour specifies a unique centre by
linearity, hence a unique key on this list. Call the list $B_v$.
For $z\in V_k$ count the centres on the list that admit a leaf
through the designated key and $z$, allowing even the centre itself
in this preliminary count. Let $Z_v$ consist of those $z$ with
more than $n^{d_i-G}$ such centres. We have
\[
 |B_v|\le n^{d_i+o(\varepsilon)},\qquad
 |Z_v|\le |B_v|n^{g_j+o(\varepsilon)}/n^{d_i-G}
             \le n^{g_j+G+o(\varepsilon)} .
\]
Thus these two sides fit the rectangle test. In the residue there
are fewer than $n^{d_i+g_j-\varepsilon}$ edges between them.
Each gives at most one centre--leaf pair for $v$, since the
part-$j$ vertex identifies the centre. Declare all such pairs
forbidden. The pairs still allowed give the required gain.

Discard as centres the edges for which any designated group has size
below $n^{g_j-\varepsilon/100}$ in the intersection. On side $j$ this
discards at most $n^{u_j+\sigma_j+g_j-\varepsilon/100+o(\varepsilon)}$
edges, a vanishing fraction since $u_j+\sigma_j+g_j=M$.
The full residue remains available for leaves. At each remaining
centre choose a leaf from each designated group. Avoid the centre
itself and any intersection with a previously chosen leaf. Each
already used vertex outside the current shared vertex excludes at
most one incident edge by linearity. This gives at least
\[
          n^{M+\sum g_i-3\varepsilon/100+o(\varepsilon)}
\]
stars before the sparse exclusions. For one sparse test the loss is
at most
\[
 n^{u_i+d_i+g_j-\varepsilon+\sum_{\ell\ne j}g_\ell+o(\varepsilon)}
       = n^{M+\sum g_i-\varepsilon+o(\varepsilon)} .
\]
There are at most twelve tests. The remaining stars have exponent
$M+\sum g_i$, with the upper bound following from the group sizes.

Finally assign independently to each physical low vertex one of nine
position names uniformly. Keep stars with the prescribed nine names
at the nine low positions. These positions are distinct within a star,
so some colouring keeps at least a $9^{-9}$ fraction. All established
upper bounds persist. This gives the required separation.
\end{proof}

If a full-exponent subfamily of these stars is projected by dropping
leaf $i$, the resulting distinct forks have exponent
\begin{equation}\label{eq:fheight}
                     h_i=M+g_j+g_k,\qquad \{i,j,k\}=\{1,2,3\}.
\end{equation}
Indeed every fork has at most $n^{g_i+o(1)}$ extensions, and the
matching upper bound on the number of forks follows by choosing the
centre and the two remaining leaves. Each retained centre count
involving just these positions still holds. The low vertex $v_i$
is now exterior.

\section{Choosing the rows and the packets}\label{sec:choices}

A fork centred at $i$, with leaves $j,k$, has exterior positions
\[
       P=\{v_i,z_{ji},z_{ki}\},\qquad Q=\{z_{jk},z_{kj}\}.
\]
Use all of $P$ as one packet. In the positive sign $P$ is old and
$Q$ is new, and in the negative sign these roles switch. We will use
two rules for $Q$. In the \emph{paired} case take both positions as
one packet. In the \emph{adaptive} case take both as one packet if
their joint support exponent is at most $2-\tau$, and take two
singletons otherwise. All decisions involving empirical support sizes
are made after the regularization described at the end of this section.

\subsection{Zero or one dense pair}

With no dense pair, keep stars, use $\tau=.4808$ and give the positive
sign the three positions $z_{12},z_{23},z_{31}$, with the complementary
positions in the negative sign. Start with singleton packets.

With one dense pair $A\gets B$ there is a choice between stars and
forks. For each $i=A,C$ test the ordered triple of low values in part
$i$, namely $(v_i,z_{ji},z_{ki})$ for the other indices $j,k$ in a
fixed order. Call a triple popular if it occurs with more than
$n^{d_i-J_i}$ different centres, where
\[
                       J_A=.116,\qquad J_C=.193 .
\]
There are at most $n^{h_i-d_i+J_i+o(1)}$ popular triples. Indeed each
triple and centre determine a distinct projected fork.
If at least a quarter of the stars have a popular triple for either
test, restrict to these stars and project away leaf $i$. Call this
the \emph{joint} case at $i$. By~\eqref{eq:fheight} it gives forks of
exponent $h=h_i$ with
\begin{equation}\label{eq:joint}
                            r_P\le h-d_i+J_i+o(1).
\end{equation}
The joint case at $A$ uses adaptive $Q$ for $B,C$ and $\tau=.364$.
The joint case at $C$ uses paired $Q$ for $A,B$ and $\tau=.287$.

If neither event occupies a quarter, remove both events and keep
the remaining stars. Use $\tau=.4035$ and the following old positions.
\begin{equation}\label{eq:signs}
\begin{array}{c|ccc}
       & e_A&e_B&e_C\\
\hline
 +     & z_{AB}&z_{BA}&z_{CA}\\
 -     & z_{AC}&z_{BC}&z_{CB}
\end{array}
\end{equation}
In the positive sign pair $z_{AB},z_{BA}$, whose joint support has
upper exponent $M+T$. In the negative sign use the adaptive rule on
$z_{BC},z_{CB}$. The two remaining positions start as singletons.
In particular, if all three values of part $A$ or part $C$ are
specified, there are at most $n^{d_i-J_i}$ possible centres.

\subsection{Two dense pairs}

Here the possibilities from Section~\ref{sec:peel} are
\begin{equation}\label{eq:types}
\begin{array}{c|cc|c|c}
 \text{type} &\text{first}&\text{second}&\text{common index}
    &(\sigma_A,\sigma_B,\sigma_C)\\
\hline
 \mathrm I   & A\gets B & C\gets A & A & (T,0,2T)\\
 \mathrm{II} & A\gets B & C\gets B & B & (T,0,T)\\
 \mathrm{III}& A\gets B & B\gets C & B & (T,T,0)
\end{array}
\end{equation}
For this subsection let $k$ be the common index, and $i,j$ the
two others. Put $D_*=T+\sigma_i+\sigma_j$. For each ordering of
$i,j$, call the data
\[
             (v_i,\ \text{centre group at }v_i,\ z_{ji})
\]
popular if they occur with more than $n^{d_i-D_*}$ different
centres. At any fixed vertex and group the number of popular values
$z_{ji}$ has upper exponent
\begin{equation}\label{eq:key}
                   g_i+g_j-d_i+D_*=d_j+T .
\end{equation}
Indeed there are at most $n^{g_i+o(1)}$ centres in the group and at
most $n^{g_j+o(1)}$ choices of leaf $j$ for each. Remembering the
group in the test saves $\sigma_i$ in this calculation.

\paragraph{Ordinary case.}
If neither ordering gives popular data on at least a quarter of
the stars, remove both events and project away leaf $k$. Take
adaptive $Q$. When leaf $i$ and $z_{ji}$ are fixed, the leaf
specifies $v_i$ and the centre group there. Thus the remaining
centre count has upper exponent $d_i-D_*$, and the reverse estimate
also holds. Furthermore,
\begin{equation}\label{eq:ordinary}
               r_P\le M-d_k+d_i+d_j+2\sigma_k+o(1).
\end{equation}
To check this, choose $v_k$ and its group at cost
$M-d_k+\sigma_k$. They determine the two rectangle indices.
By Proposition~\ref{prop:peel} the two exterior values in part $k$
cost at most $d_i+d_j+\sigma_k$ together. In~\eqref{eq:types} the
common index is a target once at gain $T$ when $\sigma_k=T$ and
never when $\sigma_k=0$.

\paragraph{Direct case.}
Otherwise keep at least a quarter with popular data in one direction,
say with target $i$. Project away leaf $i$ and use paired $Q$ from
the dense pair $j,k$. Write $\beta_i=T$ if $i$ was the target in
its dense trial with $k$, and $\beta_i=0$ otherwise. The upper bound
on $r_P$ is now
\begin{equation}\label{eq:direct}
              r_P\le M-d_i+d_j+d_k+\sigma_i+\beta_i+T+o(1).
\end{equation}
Indeed $v_i$ and its group fix the rectangle for $i,k$, giving cost
$d_k+\beta_i$ for $z_{ki}$, while~\eqref{eq:key} gives $d_j+T$ for
$z_{ji}$. In type I with $i=C$ the target gain was $2T$, but $\sigma_A$
was already $T$ at that trial. The resulting width excess is $T$ by
\eqref{eq:special}. This distinction matters in~\eqref{eq:direct}.

\subsection{The numeric choices for forks}

From now on $i$ denotes the index at which the fork is centred,
and $j,k$ the leaf indices. Put $W=\sigma_j+\sigma_k$ and
$h=M+d_j+d_k-W$. In the ordinary and direct cases let $R$ be the
excess in~\eqref{eq:ordinary} or~\eqref{eq:direct} beyond
$M-d_i+d_j+d_k$, with indices renamed as just specified. Take
$\tau=a-W-R-.001$. Table~\ref{tab:forks} includes the choices of
vertical slot for Section~\ref{sec:wiring}.

\begin{table}[ht]
\centering\small
\caption{Fork choices. The symbol $0$ denotes the centre edge and
$B$ in the last column denotes the leaf meeting it in $V_B$.
The second column names the missing leaf.}
\label{tab:forks}
\smallskip
\begin{tabular}{@{}llccclc@{}}
\toprule
Case&Centred at&$W$&$R$&$\tau$&Rule for $Q$&Vertical\\
\midrule
Joint&$A$&$0$&---&$.364$&adaptive&$0$\\
Joint&$C$&$T$&---&$.287$&paired $AB$&$B$\\
Ordinary I&$A$&$2T$&$2T$&$.326$&adaptive&$0$\\
Ordinary II&$B$&$2T$&$0$&$.403$&adaptive&$0$\\
Ordinary III&$B$&$T$&$2T$&$.3645$&adaptive&$0$\\
Direct I&$C$&$T$&$4T$&$.2875$&paired $AB$&$B$\\
Direct I&$B$&$3T$&$T$&$.326$&paired $AC$&$0$\\
Direct II&$A$ or $C$&$T$&$3T$&$.326$&paired&$0$\\
Direct III&$A$&$T$&$3T$&$.326$&paired $BC$&$0$\\
Direct III&$C$&$2T$&$T$&$.3645$&paired $AB$&$0$\\
\bottomrule
\end{tabular}
\end{table}

For example in the ordinary case of type I we have $W=\sigma_B+\sigma_C=2T$
and the shared part contributes $2\sigma_A=2T$ to $R$.
This gives $\tau=.481-4T-.001=.326$. The inequalities used below are
\begin{align}
  &2.3275\le h\le 2.481,\qquad .287\le\tau\le .403,\qquad
     \tau\le a-W-.001,\label{eq:forkdata}\\
  &h-r_P\ge\tau+.001-o(1).\label{eq:Pgap}
\end{align}
The first line follows from $W\le3T$ and the table. The second
follows from $d_i\ge a$ and the definition of $\tau$ in the last
eight rows, and from~\eqref{eq:joint} in the first two.
For paired $Q$ the joint support exponent is at most $M+T+o(1)$
except in direct I at $B$, where it is at most $M+2T+o(1)$.
For adaptive $Q$ we have $W\le2T$, $h\ge2.366$, $\tau\ge .326$,
and the vertical slot is $0$. In all adaptive cases, fixing leaf $j$
and the other leaf's exterior value in part $j$ gives the centre
gain $T+W$ at $j$, and symmetrically at $k$. This follows from the
ordinary case or, in the joint case at $A$, from the two sparse
same-part tests between $B,C$.

\subsection{Regularizing the packet supports}\label{sec:reg}

Perform the following operation after the branch and row shape have
been selected. The row count has exponent $h$, equal to
$M+\sum g_i$ for a star or given by~\eqref{eq:fheight} for a fork.
For each projection onto one, two or three low positions record, at every
row, the dyadic interval containing the multiplicity of its projected
value in this family. There are only $(\log n)^{O(1)}$ lists of
intervals. Keep one largest class. It still has exponent $h$.

For any one projection suppose the recorded multiplicity is between
$D$ and $2D$. If $r$ is the logarithm to base $n$ of the number of
surviving values, then
\[
                      D=n^{h-r+o(1)} .
\]
Indeed the new class has at most $2D$ rows per value and the old family
had at least $D$ for every value still present. We may therefore use
the upper exponent $h-r$ for the number of rows with any specified
value of this projection. The lower estimate on multiplicity is
needed only in the family before this last restriction.

A specified low vertex in a given position occurs in at most $n^{2+o(1)}$
stars or $n^{1.5+o(1)}$ forks. Choose its incident edge first, then
the other edges outwards along the row, at cost at most $.5$ each.
A low position is unique by separation. Dividing these bounds by
$D$ shows that at most $n^{r-.8+o(1)}$ surviving values of a
projection contain that vertex, by~\eqref{eq:heights}. The same
calculation gives $r\ge .8$ for large $n$, while $r\le3$ since
there are at most three positions. The star height in~\eqref{eq:heights}
follows from $\sum\sigma_i\le T$ in its two cases. This proves (P)
for all packets considered here.

We can now apply the adaptive rule. For each sign of a star we make
one final decision. Let $q_0$ be the cost of prescribing all its
current old packets and $r_*$ the logarithm to base $n$ of the joint
support of its three old positions. If $r_*\le q_0+\tau$, merge all
three into one packet, of cost $r_*-\tau\le q_0$. Otherwise retain
the partition, with $r_*>q_0+\tau$. These decisions concern disjoint
sets of positions for the two signs. For either sign the cost of
prescribing $s$ positions by whole packets is at most
$s(1-\tau)$. Indeed each singleton rank is at most $1$, the adaptive
merge costs at most $2-2\tau$, and the paired $AB$ in~\eqref{eq:signs}
has rank at most $M+T+o(1)<2-\tau$. The final merge can only lower
the total. In the positive sign of~\eqref{eq:signs} we retain also
the stronger bound on the cost of all three positions,
\begin{equation}\label{eq:strong}
                         q\le M+T+1-2\tau+o(1).
\end{equation}

\subsection{Counts common to both shapes}

Fixing one high value leaves a count of upper exponent $h-x$.
Choose its incident edge at cost $M-x$, then complete the row by
traversing each centre--leaf link once. In either direction the cost
across a link of part $j$ is at most $g_j$, since the first edge
identifies the group of the second.

Fixing all high values leaves at most $M-x$ in the exponent. Choose
the centre through its high vertex, after which every leaf is forced
by two vertices. If a low value in a specified position is also known,
the row is unique. Start with the edge containing that low and its
high, and recover adjacent edges using the known highs. Consequently,
with three high values fixed in a star or two in a fork, the upper
exponent is $M$ by filling the remaining high at cost $x$. With two
highs in a star or one in a fork and an additional low value, it is
$2x$ by filling the two unknown highs. These are precisely the
preliminary high-value bounds for Lemma~\ref{lem:wiring}.

We prove (A), (S) and (F) next. All numerical comparisons in the two
sections concern exponents. Uniform $o(1)$ errors are implicit, and
any comparison used to obtain $\kappa$ or $\rho$ has positive slack.

\section{Conditional counts for stars}\label{sec:stars}

Assume we kept stars. Write $S=\sum\sigma_i$, so
$h=M+\sum d_i-S$ and $(S,\tau)$ is either $(0,.4808)$ or
$(T,.4035)$. Fix one sign and a prescription on some of its old
packets of total cost $q$. We call the specified old positions
\emph{planted}. Write $s$ for their number. There is at most one
plant per leaf, and $q\le s(1-\tau)$.

\subsection{Internal and old vertices}

For the internal line of~\eqref{eq:anchor} we need a loss of at
least $q+\tau+\kappa$ from $h$. A specified centre low vertex
allows a count of at most $(4-s)/2$. Choose the centre through it
and then the $3-s$ free leaves. The planted leaves are forced.
Without plants a high vertex saves $x\ge .481>\tau+\kappa$ by the
one-high bound at the end of Section~\ref{sec:choices}.

With $s\ge1$, call the centre and planted leaves relevant. Any two
of their high values determine the centre and the planted leaves.
Indeed each planted leaf with known high is determined. Its common
low then fixes the centre together with the centre high or a second
such common low. Given one high anywhere in the star, specify a
further $4-s$ highs to ensure two relevant ones and the highs of all
free leaves. These extra choices cost at most $(4-s)x$. Thus the high and low
counts are both bounded by $(4-s)\max(x,.5)\le(4-s)\cdot .519$. For $1\le s\le3$,
\[
  2.8855-(4-s)\cdot .519
       > s-(s-1)\cdot .4035+\kappa\ge q+\tau+\kappa .
\]
For $s=0$ the centre low estimate suffices as well.

Now consider the first line of~\eqref{eq:anchor}. With a single
packet, the saving is its rank by regularization. When all three
positions are planted, the final merge decision and regularization
give a saving of at least $q+\tau$ whether or not a merge was made.
It remains to consider two singletons. If these are the two reciprocal
$B,C$ positions in~\eqref{eq:signs}, the adaptive rule gives a joint
rank above $2-\tau\ge q+\tau$.

For any other two singletons, order the planted leaves as $i,j$,
with label parts $b_i,b_j$, and let $k$ be the remaining leaf.
Choose $e_i$ through its specified value. Its shared vertex $v_i$
and the plant on $e_j$ give a gain $G$ if the test $(i,j,b_j)$
is available. Leaf $j$ is determined by the centre and its plant.
The count is bounded by
\[
                d_{b_i}+d_i-G+d_k .
\]
Since $q\le 2M-d_{b_i}-d_{b_j}-2\tau$, it suffices to have
\[
 G\ge M-d_j-d_{b_j}-\tau+S ,
\]
whose right side is at most $1-a-\tau+S$. With no dense pair this
is $.0382$, and both kinds of gain are at least $T$. With one dense
pair it is $.154$. The positive sign has no two distinct singletons.
The remaining possibilities in the negative sign are leaves $A,B$
or $A,C$. In each, take $i=A$. The plant on $j$ is then in the
third part, giving $G=.194$.

\subsection{One extra new vertex}

Let the new position be on leaf $i$. We require a loss of at least
$q+2\tau+\kappa$.

\paragraph{No plant.}
Choose leaf $i$ through the new label at cost at most $.5$, then
complete the row using the three group bounds. The loss is at least
$M-.5=.981>2\tau+\kappa$.

\paragraph{One plant.}
If it is on $i$, the two low values determine leaf $i$, leaving only
the three group costs. The loss $M$ exceeds $1+\tau+\kappa$.
Otherwise let $j$ be the planted leaf, $b$ the part of its plant,
and $k$ the remaining leaf. Choose leaf $j$ through its plant, the
centre through its group and then the free leaf $k$. Leaf $i$ is
forced. The cost is at most $d_b+g_j+g_k$, so the loss is at least
$M-d_b+g_i$. This suffices since $q\le M-d_b-\tau$ and
$g_i\ge\tau+.0002$.

\paragraph{Two plants, neither on $i$.}
Of the two planted leaves, choose one with index $j$ different from
the part of the new label. Choose this leaf through its plant at
cost at most $.5$. We know $v_j$, so the third-part gain against the
new label leaves at most $.5-.194=.306$ for the centre. Every leaf
is now forced. The loss is at least $2.8855-.806>2+\kappa$.

\paragraph{Two plants, one on $i$.}
Leaf $i$ is fixed. Let $j$ denote the other planted leaf and $k$
the free leaf. If the plants make up the positive $AB$ packet, the
centre and free leaf together cost at most $g_i+g_k$. Thus the loss
is at least $M+g_j$, whereas $q+2\tau+\kappa\le M+T+\tau+\kappa$.
Here $g_j\ge .4425$ and $T+\tau+\kappa=.4421$.

In the other cases use the gain $G$ from $v_i$ and the plant on
leaf $j$. The count is at most $d_i-G+g_k$, giving loss at least
\begin{equation}\label{eq:twoplants}
                       M+d_j-\sigma_i-\sigma_j+G .
\end{equation}
With no dense pair we have $G\ge T$. With one dense pair only the
negative sign remains. For $B,C$ both group exponents are zero and
$G=T$. For $A,B$ both plants are in $C$ and $G=.194$. For $A,C$
use the gain $2T$ for $C\gets A$ when $i=C$. When $i=A$ the
plant on $C$ is in $B$ and $G=.194$. In each case
\eqref{eq:twoplants} is at least $M+a+T=2.0005>2+\kappa$.

\paragraph{Three plants.}
Leaf $i$ is fixed. If one of the two other plants is outside part $i$,
it gives a third-part gain $.194$ against $v_i$. This always happens
in the cyclic case. In~\eqref{eq:signs} the exceptions are $i=A$ in
the positive sign and $i=C$ in the negative sign. In each exception
we know the entire triple in part $i$, so the removal of popular
triples gives gain $J_A=.116$ or $J_C=.193$, respectively.
Since the centre determines the planted leaves, the loss is at
least $M+2a-S+G$. In the positive exception this is $2.5205$, and
\eqref{eq:strong} gives $q+2\tau\le2.5195$. In all other one-pair
cases the loss is at least $2.5975$, while $q+2\tau\le3-\tau=2.5965$.
With no dense pair the two bounds improve to $2.637$ and $2.5192$.
This verifies the new-vertex line of~\eqref{eq:anchor}.

\subsection{The transition count}

With two specified high slots and $s\ge1$ plants, the count has upper
exponent $(3-s)/2$. For $s=1$, start with the planted leaf through
its plant, then choose the centre, then the other leaves. The two
edges with supplied highs are determined when reached, and the other
two cost at most $.5$ each. With $s=2$, two relevant highs leave at
most the free leaf to choose. If one supplied high is on the free
leaf, a single relevant high remains. With the centre high given,
choose a planted leaf through its plant. With a planted leaf high
given, that leaf is fixed and we choose the centre through it.
Either choice costs at most $.5$ and fixes everything else.
With $s=3$ the two relevant highs already suffice.

Since $\tau\le .5$, the margin for condition (S) is at least
\[
 h-2x-(3-s)/2-s(1-\tau)
   \ge 2.8855-1.038-3\cdot .5965=.058>\rho .
\]
This completes all the star estimates.

\section{Conditional counts for forks}\label{sec:forks}

Use the notation of Table~\ref{tab:forks}, with $i$ the missing index
and $j,k$ the leaves. In particular $P$ contains one value in $V_i$
on each of the three edges. The two positions of $Q$ are reciprocal.
Write $q_P=r_P-\tau$, write $q_Q$ for the cost when all of $Q$ is
planted, and use $r_Q$ for the joint rank of its two positions.
By~\eqref{eq:Pgap} and the packet rules,
\begin{equation}\label{eq:costs}
 q_P\le h-2\tau-.001,\qquad
 q_Q\le
 \begin{cases}
   1.558-\tau&\text{in paired cases},\\
   2-2\tau&\text{in adaptive cases}.
 \end{cases}
\end{equation}
Here and below the conventions on exponent errors from
Section~\ref{sec:reg} apply.

\subsection{Anchor estimates}

Without plants the one-high bound saves $x$. A specified low vertex
saves at least $h-1.5\ge .8275>2\tau+\kappa$. For the old line of
\eqref{eq:anchor}, one packet is handled by regularization. If two
singletons are planted, the adaptive rule and regularization give a
loss of $r_Q>2-\tau\ge q_Q+\tau$.

\paragraph{Planting $P$.}
Any one extra internal or new vertex determines the row. Together
with the plant on the same edge it determines that edge. Continue
along the centre--leaf links, using the plant on each new edge to
recover it. This suffices by~\eqref{eq:costs}.

\paragraph{Planting all of $Q$.}
A further label on any edge leaves a count of at most $.5$.
On a leaf it determines the leaf, and one can choose the centre
through the common low vertex. On the centre, choose a leaf through
its plant and recover the centre using the given label and the
leaf's common low. If the common low is itself the given label,
the leaf is determined and the centre can be chosen through that
low. This proves the internal line, since
$h-.5\ge1.8275$ and $q_Q+\tau\le\max\{1.558,2-\tau\}\le1.713$.

For a new label we need a saving $q_Q+2\tau+\kappa$.
In paired cases a new label on leaf $j$ fixes that leaf, leaving at
most $g_j$ for the centre, then the last leaf is fixed. The loss
is at least $M+g_k\ge M+.404$. In all paired cases except direct I
at $B$ we have $r_Q\le M+T$ and $\tau\le .3645$. In the exceptional
case $r_Q\le M+2T$ and $\tau=.326$. Thus $r_Q+\tau+\kappa\le M+.4031$
in either case. A new label on the centre is $v_i$, so a third-part
test with one of the plants leaves at most $.5-.150=.350$ for
the centre. The loss is at least $2.3275-.350>M+.4031$.

In adaptive cases $q_Q+2\tau\le2$. A new label on leaf $j$ fixes
the leaf and the group at $v_j$. Use the gain $T+W$ from the plant
on leaf $k$ in part $j$. The loss is at least
\[
                  h-d_j+T+W=M+d_k+T\ge 2.0005.
\]
The centre case gives loss at least $h-.350\ge2.016$.
The two leaves can be interchanged throughout.

\paragraph{Planting a singleton of $Q$.}
This can occur only in an adaptive case. Suppose the plant is
$z_{jk}$ of rank $r\le M-d_k$. A further value on the same leaf
determines it, giving a loss of at least $M$. For a value on the
centre, choose leaf $j$ through its plant, then determine the
centre and choose leaf $k$, at total cost at most $d_k+g_k$.
If $v_j$ was specified, use the preceding same-leaf bound.
For a further value on leaf $k$ outside the centre, choose leaf $j$
and the centre through its group. The other leaf is forced, and
the cost is at most $d_k+g_j$. Subtracting these costs from $h$ gives
at least $r+\tau+\kappa$, since
$\min(g_j,g_k,d_k)\ge a-W\ge\tau+.001$. This proves (A).

\subsection{The partner of an anchor}

The vertical high of the partner is known. A $P$ prescription
determines the row and $h-x-q_P\ge 2\tau+.001-x\ge .056$.
With both positions of $Q$ planted, a high leaves at most $.5$.
In the paired case this saves at least
$2.3275-.519-.5=1.3085$ from $h-x$, above $q_Q\le1.271$.
In the adaptive case the vertical high is on the centre. We can
start with either planted leaf and then recover the centre and the
other leaf, at cost at most $\min(d_j,d_k)$. Thus the saving is at
least $M+a-W-x\ge1.366$, above $q_Q\le1.348$.

One singleton and any one high leave at most $1$. If the high is
on the planted leaf, that leaf is fixed and the other two edges cost
at most $.5$ each. Otherwise choose the planted leaf through its
plant, and the high determines one of the next two edges when reached.
The saving from $h-x$ is at least $.8085$, above
$1-\tau\le.674$. This verifies the first part of (F), with the
required margin $\rho=.005$.

\subsection{A prescribed column away from the anchor}

Let $H_1=2h-3x$, the lower exponent of a transition degree after
trimming. The specified horizontal pair supplies one high on each
row. We consider either horizontal side and either sign on the first
row. There are two choices of vertical slot in the table.

Suppose just one row is tested. Choose it first at cost $c$ with its
incoming high and its plants. Its partner now has the incoming and
vertical highs specified. If the vertical slot is $0$ and the incoming
slot is $j$, choose the centre through its high and recover leaf $j$,
then choose leaf $k$. The cost for the partner is at most
$M-x+g_k=h-x-g_j$. For vertical slot $B$ we have $g_B=d_B\ge a$
in both applicable cases. If the incoming high is on the centre,
start there and recover leaf $B$. If both given highs are on leaves,
choose the other leaf through its high, then its centre through their
group and recover leaf $B$. Both bounds are $h-x-g_B$.
Consequently the saving from $H_1$ is at least
\begin{equation}\label{eq:transition}
 h-2x+G-c,\qquad
 G=\begin{cases}
       g_j&\text{vertical slot }0,\ \text{incoming slot }j,\\
       g_B&\text{vertical slot }B.
    \end{cases}
\end{equation}

\paragraph{Only $P$.}
Here $c=0$. With vertical slot $0$,
$2x-G\le1.038-.404=.634$ and $2\tau\ge.652$.
With vertical slot $B$, $2x-G\le1.038-.481=.557$ and
$2\tau\ge.574$. By~\eqref{eq:costs} the saving exceeds $q_P+\rho$.

\paragraph{Only the two positions of $Q$.}
In paired cases with vertical slot $0$, the incoming high determines
the planted leaf $j$, so $c\le g_j$. The saving is at least
$h-2x\ge1.2895>1.271+\rho$. For vertical slot $B$ use $c\le.5$
and $h\ge2.4045$ in the two applicable rows of the table. This gives
at least $2.4045-1.038+.481-.5=1.3475$.
In adaptive cases the incoming high determines leaf $j$.
Its group gives $c\le d_j-(T+W)$ as in the anchor argument.
Thus~\eqref{eq:transition} is at least
\[
              h-2x-\sigma_j+T+W
         \ge 2.443-1.038-.077+.0385=1.3665>1.348+\rho .
\]

\paragraph{Only one singleton.}
As for the partner bound we can take $c\le1$, giving loss at least
$2.3275-1.038+.404-1=.6935>.674+\rho$.

\paragraph{Both rows tested.}
One row has $P$ planted, so its incoming high determines that row
and hence the vertical high. The other row now has two highs. If
both $Q$ positions are planted, the row is determined. Either both
leaves are fixed or one is fixed and its shared vertex determines
the centre with the centre high. With one singleton, the count is
at most $.5$. If the planted leaf has its high, choose the centre
or the remaining leaf as needed. Otherwise the two highs are on
the centre and the other leaf, so choosing the planted leaf suffices.
The budget after the $P$ cost is
\[
                   H_1-q_P\ge h-3x+2\tau+.001 .
\]
For paired $Q$ this is at least $2.3275-1.557+.574+.001=1.3455$,
above $1.271+\rho$. For adaptive $Q$ it is at least
$2.366-1.557+.652+.001=1.462$, above both $1.348+\rho$ and
$.674+.5+\rho$. This proves (F).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume there are arbitrarily large counterexamples. Apply
Propositions~\ref{prop:reduction} and~\ref{prop:peel} and the choices
of Section~\ref{sec:choices}. In every branch we have (P) and (A),
and Lemma~\ref{lem:wiring} gives (B). Proposition~\ref{prop:states}
now contradicts the absence of a witness.

For clarity, the length bound $B_*$ depends only on the numerical
conditions of Lemma~\ref{lem:bridge}. It bounds the number of rows
by $4B_*$. Thus the constant $k$ in the state graph and then $\zeta$
and $\nu$ can be fixed independently of $n$. The errors in all
row estimates tend to zero, including after multiplication by this
fixed length bound. In particular the argument gives the stated
strict inequality eventually, with no $o(1)$ added to the exponent
$1481/1000$.
\end{proof}

\section{A reversible bridge}\label{sec:bridge}

We prove Lemma~\ref{lem:bridge}. The comparison with an open walk will
depend on how many of the positions are tested. In the most delicate
case, where just the anchor is tested, we will use an exact marginal.

\begin{proof}[Proof of Lemma~\ref{lem:bridge}]
Write $d(v)=|\cC(v)|$, and on either side put
$\pi(v)=d(v)/|\cC|$. An ordinary walk chooses a uniform incident
edge at each step. A stationary open walk starts from $\pi$ on a
specified side. Each step then has the uniform law on $\cC$.
Indeed the mass assigned to any incident edge at its starting
vertex $v$ is $\pi(v)/d(v)=1/|\cC|$. This also proves reversibility,
including the identity of each parallel edge. Given the edge at one
specified step, the two continuations outwards from its endpoints
are independent ordinary walks. This follows by reversing the portion
before that step and factoring the path probability.

\paragraph{Choosing the length.}
For even positive $s$ write $K_s$ for the $s$-step transition kernel on
$U_0$, and let
\[
 W_s(u,v)=\frac{K_s(u,v)}{\pi(v)},\qquad
 I_s=\sum_{u,v\in U_0}\pi(u)K_s(u,v)\log W_s(u,v),
\]
with zero terms taken as zero. The density $W_s$ is symmetric and
$I_s$ is the mutual information of the endpoints. By convexity of
$t\log t$ and~\eqref{eq:hit}, $0\le I_s\le 10\log n$. Also
$I_{s+2}\le I_s$, since
$W_{s+2}(u,v)=\sum_z K_2(v,z)W_s(u,z)$ and $\pi K_2=\pi$.

Fix $C=2000$, $\eta=1/1000$, and an integer $D>1000C/\eta$.
Telescoping over $g=2C^j$, $0\le j<D$, gives a choice with
\begin{equation}\label{eq:bridgegap}
       I_g-I_{Cg}\le \frac{\eta}{100C}\log n .
\end{equation}
Take $L=Cg$ and, for instance, $B_*=2C^{D+1}$. Divide the $2L$
steps into $2C$ consecutive intervals of $g$ steps each.

\paragraph{Closing and cutting.}
Sample a stationary walk of length $L$ from $u$ to $v$ in $U_0$,
with both endpoints random. Given $u,v$, independently sample an
ordinary walk of length $L$ from $v$ conditioned to finish at $u$.
Its reverse has the same conditional law as the first half, so each
half separately has the stationary open law. A particular labelled
closed trajectory $(v_0,e_1,v_1,\ldots,e_{2L},v_{2L})$ of positive
mass, with $v_0=v_{2L}=u$ and $v_L=v$, has probability
\begin{equation}\label{eq:trajectory}
 \frac{1}{W_L(u,v)}\prod_{j=0}^{2L-1}\frac{1}{d(v_j)} ,
\end{equation}
since $\pi(u)/K_L(v,u)=1/W_L(u,v)$. The event $W_L(u,v)<n^{-1}$
has probability at most $n^{-1}$, by integrating this density of the
endpoint pair against $\pi\otimes\pi$. Off this event, the ratio
in~\eqref{eq:trajectory} to the probability of the same trajectory
under the stationary open law of length $2L$ is at most $n^{11}$.

Now omit one interval, running from $x$ to $y$, and read the rest
cyclically from $y$ to $x$. Both designated endpoints $u,v$ are
visible in this complementary path, even if one is an interval
boundary. Summing~\eqref{eq:trajectory} over the missing steps
introduces $K_g(x,y)$, whereas a stationary open comparison begins
at $y$ with probability $\pi(y)$. Thus the likelihood ratio for
the complementary path is
\[
                       Z=\frac{W_g(x,y)}{W_L(u,v)}
\]
on its support. The omitted interval is contained in one stationary
half. Consequently the expected $\log Z$ under the closed law equals
$I_g-I_L$. Its negative part has expectation at most $1/\mathrm e$,
since $z(-\log z)_+\le 1/\mathrm e$ under integration against the
comparison law. Hence
\[
       \Prb(Z>n^\eta)\le
        \frac{I_g-I_L+1/\mathrm e}{\eta\log n}.
\]
Discard these exceptional paths for every interval, as well as the
exception for the full trajectory. By~\eqref{eq:bridgegap} the lost
mass is at most
$n^{-1}+2C(1/(100C)+1/(\mathrm e\eta\log n))<1/4$
eventually. Keep the remaining measure unnormalized. For each cut its
projection onto the complementary path is bounded by $n^\eta$ times
the stationary open law. The entire measure is bounded by $n^{11}$
times the full open law.

\paragraph{Removing coincidences.}
For any two steps choose an interval containing neither, keeping
the original direction of traversal on the complementary path.
In its open law, expose through the vertex just before the later step.
The earlier emission contains at most $32$ symbols. The chance of
hitting any of them is at most $32n^{-1/100}$ by~\eqref{eq:hit}.
In the remaining measure sum over all pairs, paying $n^\eta$ for
each comparison. This costs at most
$(2B_*)^2\,32n^{\eta-1/100}=o(1)$. The clean trajectories thus
retain mass at least $1/2$.

\paragraph{Testing positions.}
Let $p$ be the number of tested positions other than the anchor in
\eqref{eq:bridge}. In a stationary open comparison containing all
these positions and the anchor, expose the anchor edge first and
then the two independent continuations. In either direction a tested
step costs at most $n^{-q_i-1/200}$ conditionally on the past.
The resulting open probability is at most
\[
               \frac{|Y|}{|\cC|}\, n^{-p/200}\prod_{i\in Z}n^{-q_i}.
\]
For $1\le p<2200$, one of the $4000$ intervals avoids all $p+1$
positions. The loss $n^\eta$ for cutting there is covered by
$n^{p/200}$. For $p\ge2200$, compare on the full trajectory and
use $n^{11}\le n^{p/200}$. Finally, for $p=0$ use the uniform
edge marginal of the original closed law directly. Dividing by
the retained mass costs at most two, which suffices
for~\eqref{eq:bridge}.
\end{proof}

\section{A closed walk with at most two changes per coordinate}
\label{sec:walk}

We prove Theorem~\ref{thm:walk}. We use the notation of its statement,
including the distinction between a state index and its set of
coordinates. The probability distributions below are on the indices.
The cut estimate concerns the graph on indices, while the penalty in
the variational problem depends only on their sets of coordinates.

\subsection{A cut inequality}

Following the density selection in~\cite[Lemma 4.1]{Lin}, pass to an
induced subgraph maximizing average degree divided by the logarithm
of its order over all choices of order at least two. Keep
the name $G$ and the original $D,L,J$, and denote the new order and
average degree by $N,d$. Thus
\[
            \frac d{\log N}\ge \frac D{Ct\log n}.
\]
For a nonempty set $Z$ of states, the number of edges leaving it is
at least
\begin{equation}\label{eq:cut}
              \frac d{2\log N}|Z|\log\frac{N}{|Z|}.
\end{equation}
Indeed, the induced edges in $Z$ and in its complement number at most
$d|Z|\log|Z|/(2\log N)$ and
$d(N-|Z|)\log(N-|Z|)/(2\log N)$ respectively.
These bounds include singletons and the empty set, with $0\log0=0$.
Subtract both bounds from $dN/2$ and drop the nonnegative contribution
of the complement.

For a probability vector $p$ write
$H(p)=-\sum_u p_u\log p_u$ and $\gap(p)=\log N-H(p)$.
Integration of~\eqref{eq:cut} over $Z_s=\{u:p_u\ge s\}$ for $s>0$
gives
\begin{equation}\label{eq:coarea}
       \sum_{u\to v}(p_u-p_v)_+
           \ \ge\ \frac{D}{2Ct\log n}\gap(p).
\end{equation}
In fact $\int|Z_s|\,ds=1$ and $p$ is the mixture of the uniform laws on
the nonempty $Z_s$ with weights $|Z_s|\,ds$. Concavity of entropy
gives $\int |Z_s|\log |Z_s|\,ds\le H(p)$.

\subsection{Reachable states and the variational problem}

Fix a state $S$. Call a walk from $S$ admissible if its marker sets
are pairwise disjoint, it never inserts an element of $S$, and it
inserts any other element at most once. It \emph{pays for} every marker
it uses and each element outside $S$ which it inserts and subsequently
removes. For $A\subseteq\Omega\cup\Lambda$ let $U_A$ consist of the
states reachable by admissible walks paying only for labels in $A$.
In particular $S\in U_A$ by the walk of length zero. Reachability is
increasing in $A$.

Suppose the conclusion of Theorem~\ref{thm:walk} fails. For every $A$,
\begin{equation}\label{eq:complement}
                    U_A\cap U_{A^c}=\{S\}.
\end{equation}
Indeed, two walks to the same state $T\ne S$ would close up by reversing
the second walk. The elements in $S\sym T$ each change once per walk.
The elements in $S\cap T$ never change. Any other changing element
is paid for on one walk, so it changes twice there and cannot change on
the other walk. The marker sets are disjoint across both walks.

Set
\[
     \epsilon=\frac{\gamma}{10(k+1)},\qquad B=n^\epsilon,\qquad
     \tfrac1{10}\le g\le n^3/10,\qquad R=gB.
\]
We may assume $B\ge10$, so $R\ge1$.
For states $u,w$ and a real vector $z$ on the state space define
\[
 K_A(u,w)=B^{|(u\cap w)\setminus(S\cup A)|}-1,\qquad
 P_A(z)=z^\top K_A z.
\]
This kernel is entrywise nonnegative and positive semidefinite. To see
this, expand the power as a product of $1+(B-1)$ over the intersection
and subtract the empty term. Each nonempty
$T\subseteq\Omega\setminus(S\cup A)$ contributes the outer product
of the indicator $u\mapsto\ind{T\subseteq u}$ with itself,
multiplied by $(B-1)^{|T|}$. For $A\subseteq A'$ the difference
$K_A-K_{A'}$ has the same two positivity properties.

Consider the minimum
\begin{equation}\label{eq:objective}
        F_A=F_A(g)=\min_{p\in\cP(U_A)}
                 \left\{\gap(p)+R P_A(p)\right\},
\end{equation}
where the probability vectors in $\cP(U_A)$ are extended by zero to
all other states. The minimum is attained by compactness and is unique
by strict convexity. It decreases weakly as $A$ increases. Write
$p^A$ for the minimizer. It is positive at every state of $U_A$.
Indeed, moving a mass $h$ to a zero coordinate from a positive one
would change the objective by $h\log h+O(h)$ as $h\downarrow0$,
with the graph and parameters fixed.

Write $p=p^A$. Stationarity under transfers between positive
coordinates gives a common value of $\log p_u+2R(K_Ap)_u$ on $U_A$.
Averaging with weights $p_u$ gives
\begin{equation}\label{eq:stationary}
       \log p_u=F_A-\log N+R P_A(p)-2R(K_Ap)_u,\qquad u\in U_A .
\end{equation}

\subsection{The loss from changing a single label}

In this subsection let $A'=A\cup\{c\}$, $p=p^A$, $p'=p^{A'}$,
$K=K_A$, $K'=K_{A'}$, $P=P_A$ and $P'=P_{A'}$.
Write $\Delta=F_A-F_{A'}\ge0$. Substituting~\eqref{eq:stationary}
at $A'$ into $\KL(p\Vert p')=\sum_{u:p_u>0}p_u\log(p_u/p'_u)$ gives
\begin{equation}\label{eq:identity}
   \Delta=\KL(p\Vert p')+R P'(p-p')+R\big(P(p)-P'(p)\big).
\end{equation}
All three terms are nonnegative. The squared Hellinger distance in
the convention $\sum_u(\sqrt{p_u}-\sqrt{p'_u})^2$ is bounded by
$\KL(p\Vert p')$, by $\log x\le x-1$ applied to $\sqrt{p'_u/p_u}$.
Hence
\begin{equation}\label{eq:generic}
 \sum_{u:p_u\ge2p'_u}p_u\le16\Delta,\qquad
 \sum_{u:p'_u\ge2p_u}p'_u\le16\Delta.
\end{equation}
In particular the second bound covers states entering the support.

\begin{lemma}\label{lem:source}
If $c\in\Omega\setminus(S\cup A)$ and $F_A\le4g$, then
\[
          \sum_{u:\ c\in u,\ p_u\ge2p'_u}p_u
                    \le \frac{12\Delta}{\sqrt{B-1}}.
\]
\end{lemma}
\begin{proof}
Let $r$ be $p$ restricted to the indicated states and zero elsewhere,
$a=\sum_u r_u$, $y=\sqrt{B-1}$, $x=ya$ and $h=p-p'$.
When $u,w$ both contain $c$ we have
$(K-K')(u,w)=(B-1)(1+K'(u,w))$. Thus
\begin{equation}\label{eq:gain}
 R x^2+R y^2P'(r)\le R(P(p)-P'(p))\le\Delta,\qquad R P'(h)\le\Delta .
\end{equation}
If $\Delta\ge1$ this already gives $x\le\Delta$. Otherwise $x\le1$.
Also $P'(p)\le P(p)\le4/B\le1$.

Subtract the two stationarity equations, multiply by $r_u$ and
sum over the support of $r$. Since $r^\top(K-K')p\ge0$ and
$\log 2\ge1/2$, this yields
\[
          x/2 \le x\Delta+xR(P(p)-P'(p'))-2Ry r^\top K'h .
\]
For the middle term use
$P'(p)-P'(p')=2p^\top K'h-P'(h)$ and
\[
       2Rx p^\top K'h\le R x^2 P'(p)+R P'(h)\le 2\Delta .
\]
Together with~\eqref{eq:gain} and $x\le1$, this bounds
$xR(P(p)-P'(p'))$ by $3\Delta$. Finally
$-2Ry r^\top K'h\le R y^2P'(r)+R P'(h)\le2\Delta$.
Both bilinear inequalities follow by nonnegativity of the quadratic
form on a sum or difference. We conclude $x/2\le6\Delta$.
\end{proof}

\subsection{Transport between reachable states}

For a fixed $A$ and $p=p^A$ we have
\begin{equation}\label{eq:transport}
 \sum_{\substack{u\to v\\u,v\in U_A}}(p_u-p_v)_+
       \le 2R B^k L(1+P_A(p)).
\end{equation}
Indeed $(p_u-p_v)_+\le p_u(\log p_u-\log p_v)_+$ on this support.
By~\eqref{eq:stationary} the right side for one edge is bounded by
\[
              2R p_u\sum_w p_w(K_A(v,w)-K_A(u,w))_+ .
\]
For fixed $u,w$ a summand can be positive only on an edge inserting
an element of $w$. At most $L$ edges qualify by~\eqref{eq:ins}, and
the kernel increase is at most $B^k(1+K_A(u,w))$. Summation
gives~\eqref{eq:transport}. In particular the sum of $p_u$ on these
internal oriented edges with $p_u\ge2p_v$ is at most twice this bound.

\subsection{A random palette and a moving scale}

Include each label of $\Omega\cup\Lambda$ in $A$ independently with
probability $q\in[1/4,1/2]$. For $Y_A=F_A(g)/g$, put
\[
 \phi(z)=
 \begin{cases}4z-z^2/2 & z\le4,\\8 & z\ge4,\end{cases}
 \qquad f_A=\phi(Y_A),\quad \Psi(q,g)=\E_q f_A .
\]
For the derivative in $q$ we use the Russo--Margulis formula
\cite[Fact 3.8]{Lin}. It follows by using one inclusion probability
per label, differentiating the resulting multilinear polynomial in
each variable and summing after setting them all equal. With $A-c=A\setminus\{c\}$ and $A+c=A\cup\{c\}$, it is
\begin{equation}\label{eq:russo}
       T=-\partial_q\Psi=\sum_c\E_q\left[f_{A-c}-f_{A+c}\right]\ge0 .
\end{equation}
For the scale derivative we have
\begin{equation}\label{eq:scale}
       \partial_{-\log g}\Psi
                =\E_q\left[(4-Y_A)_+\frac{\gap(p^A)}g\right].
\end{equation}
Indeed $Y_A$ minimizes $\gap(p)/g+B P_A(p)$ on a fixed compact
simplex. The unique minimizer is continuous in $g>0$, since every
subsequential limit of minimizers as the scale tends to $g$ minimizes
at $g$. Evaluating the two objectives at each other's minimizers
bounds the difference quotient in $1/g$ between the corresponding two
deficits. This gives~\eqref{eq:scale} by the chain rule. The penalty
contributes no term to this derivative.

\begin{lemma}\label{lem:boundary}
For $0<a\le1$, define
\[
        H_A^\partial=\sum_{\substack{u\to v\\ u\in U_A,\ v\notin U_A}}p^A_u .
\]
Uniformly in $q,g$ in the indicated ranges,
\[
 \E_q\!\left[\ind{Y_A\le4-a} H_A^\partial\right]
     \ll_k L+R B^k L+
           \left(a^{-2}L+\frac g a\left(L+\frac J{\sqrt B}\right)\right)T .
\]
\end{lemma}

\begin{proof}
Fix $A$ with $Y_A\le4-a$. Edges inserting a member of $S$ have total
source mass at most $L$ by~\eqref{eq:ins}. Consider a remaining
boundary edge $e:u\to v$. Starting at $A$, make the following edits,
in a fixed order within each phase and skipping changes that would
leave the palette unchanged.
\begin{enumerate}
 \item Delete all labels in $(v\setminus u)\cup I_e$.
 \item Add all labels in $I_e\cup((u\setminus v)\setminus S)$.
\end{enumerate}
There are at most $2k$ distinct labels involved and at most $3k$
edits, since a marker may be edited twice.

If $u$ is reachable after the deletions, $v$ is reachable at the end.
In fact a walk then reaching $u$ has used no marker of $I_e$.
It has never inserted any element of $v\setminus u$, since such
an element is outside $S$ and absent at $u$, so would have been
paid for. Appending $e$ is admissible and the additions cover all
new payments.

For each intermediate palette $A_*$ use its own $Y_{A_*}$ and
$p^{A_*}$ with $g$ fixed. We assign the original mass $p^A_u$ to a
comparison along this sequence as follows.

\begin{enumerate}
 \item During the deletions, stop if the increase of $Y$ at the
 current edit is at least $a/(4k)$. Give this test priority at that
 edit. Before it there have been at most $2k-1$ smaller increases,
 so along the first $a/(4k)$ of the increase the derivative of
 $\phi$ is at least $a/2$. Thus the change of $f$ is at least
 $a^2/(8k)$. Assign the mass to this large change.
 \item At any edit, if the mass at $u$ drops to at most half its
 previous value, stop and use this comparison. This includes loss of
 reachability. In the absence of the preceding large-change event
 every comparison so far has both $Y$-values at most $4-a/2$,
 because additions decrease $Y$. Its unscaled cost difference
 therefore satisfies
 \begin{equation}\label{eq:small}
                |\Delta F|\le (2g/a)|\Delta f|.
 \end{equation}
 \item If neither stopping rule applies, $u$ and $v$ are reachable
 at the final palette. If the mass there at $v$ is less than half
 that at $u$, use the transport bound~\eqref{eq:transport} at this
 palette. Otherwise follow the masses at $v$ backwards through the
 additions until the first fall by a factor at least two. Such a fall
 occurs since $v$ was unreachable just after the deletions. Use this
 comparison, which also satisfies~\eqref{eq:small}.
\end{enumerate}

The original mass is always bounded by the mass just before the
selected comparison, in its direction of traversal, times a constant
depending only on $k$. Indeed, prior comparisons followed in either direction
lose at most a factor two each. This includes the one comparison
between the final masses at $u$ and $v$.

We give the summation details, since the distinction between the two
endpoints of an edge matters. For a fixed oriented edge, replacing
the original random palette by the palette at a specified comparison
changes upper bounds on sums of nonnegative quantities by only a
factor depending on $k$. Outside the at most $2k$ edited labels
membership is unchanged. There are at most $2^{2k}$ original
membership patterns, and each ratio of product probabilities is
at most $3^{2k}$. We can sum over all edit positions and all patterns
before relaxing the stopping rule, retaining the direction and label
of the comparison and the necessary mass or scale conditions.
In particular we may sum first at a fixed intermediate palette and
a fixed edited label $c$. The two compared palettes are then
$A_*-c,A_*+c$.

For a large deletion at $u$, at most $L$ edges per source can
be responsible for $c$, by~\eqref{eq:ins} or~\eqref{eq:marker}.
The pre-edit masses sum to one, and the change of $f$ is at least
$a^2/(8k)$. These events thus contribute $O_k(a^{-2}LT)$
by~\eqref{eq:russo}.

For a halving at $u$ during a deletion or the addition of a marker,
the multiplicity is at most $L$ and~\eqref{eq:generic} applies in
the appropriate direction. For a halving at $u$ during the addition
of $c\in(u\setminus v)\setminus S$ the multiplicity may be $J$.
Here $u$ contains $c$ and the pre-edit palette lacks $c$.
Lemma~\ref{lem:source} applies to exactly this collection of source
states. For a backwards halving at $v$ the forward step was an
addition, so in reverse the edge either uses marker $c$ or inserts
$c$ at $v$. Its multiplicity at $v$ is at most $L$. Summing these
cases by~\eqref{eq:generic}, Lemma~\ref{lem:source},
\eqref{eq:small} and~\eqref{eq:russo} gives
$O_k((g/a)(L+J/\sqrt B)T)$.
Finally the transport case costs $O_k(R B^k L)$ by
\eqref{eq:transport}, since $P_{A_*}(p^{A_*})\le4/B$ there.
This proves the lemma.
\end{proof}

\subsection{Integrating the differential inequality}

Take $a=n^{-\epsilon/10}$. On $4-a<Y_A\le4$ the integrand
in~\eqref{eq:scale} is at most $4a$ because $\gap(p^A)/g\le Y_A$.
For $Y_A\le4-a$ use~\eqref{eq:coarea}, separating its left side
into transport within $U_A$ and the boundary. Equations
\eqref{eq:transport}, \eqref{eq:scale} and
Lemma~\ref{lem:boundary}, with $R=gB$ and $g\ge1/10$, yield
\begin{equation}\label{eq:differential}
 \partial_{-\log g}\Psi
 \le 4a+O_{C,k}\left(\frac{t\log n}{D}
       \left[B^{k+1}L+a^{-2}(L+J/\sqrt B)T\right]\right).
\end{equation}
Here $t B^{k+1} L/D=n^{-9\gamma/10}$, and
$t a^{-2} J/(D\sqrt B)=n^{\zeta-3\epsilon/10}$ with
$\zeta<\epsilon/100$. The remaining term $t a^{-2}L/D$
is $n^{-\gamma+\epsilon/5}$. These powers absorb the factors
of $\log n$ and fixed constants, so the right side is at most
$5a+aT$ for large $n$.

Put $s_*=3\log n$ and for $0\le s\le s_*$ follow the path
\[
             q(s)=\tfrac12+a(s-s_*),\qquad
             g(s)=\tfrac1{10}\exp(s_*-s).
\]
Since $as_*=o(1)$, the path stays in the prescribed ranges.
The contribution from changing $q$ is $-aT$, so the total derivative
of $\Psi$ is at most $5a$. Initially the point mass at $S$ has zero
penalty, so $Y_A\le10\log N/n^3\le 1/2$ for every $A$ when $n$ is
large, by $\log N\le Ct\log n$ and $t\le n$. Consequently
\[
                  \Psi(1/2,1/10)\le\phi(1/2)+o(1)=15/8+o(1).
\]
By~\eqref{eq:complement}, at least one of $U_A,U_{A^c}$ has size
at most $(N+1)/2$. A law supported on that set has deficit at
least $\log(2N/(N+1))\ge\log(4/3)$ since $N\ge2$. At the terminal
scale one of $Y_A,Y_{A^c}$ therefore exceeds $2$. As $A,A^c$ have
the same law at $q=1/2$, we obtain $\Psi(1/2,1/10)\ge\phi(2)/2=3$,
a contradiction. This proves Theorem~\ref{thm:walk}.
\qed

\section{Scope and verification}\label{sec:formal}

\subsection{What remains open}

The gap between $4/3$ and $1.481$ remains. The following three
constraints illustrate the choice of exponent. Write $\tau_0=.4808$
and $\tau_1=.4035$ for the two star cases. With no dense pair,
prescribing one old position and the new position on the same leaf
saves $M=1+a$. Two old singletons can require the same-part gain
$1-a-\tau_0$. With one dense pair, prescribing the positive pair
and a new position on one of its leaves can leave just $a-T$ in
the saving beyond $M$. Our estimates in Section~\ref{sec:stars}
therefore use
\[
  a>\tau_0+\kappa,\qquad
  T>1-a-\tau_0,\qquad
  a-T>T+\tau_1+\kappa .
\]
The respective margins are $.0001$, $.0003$ and $.0004$. Lowering
$\tau_0$ or $\tau_1$ also increases the costs $r_p-\tau$ of fixed
old words. These particular inequalities concern our estimates and
give no lower bound on the extremal function. We have neither a
matching construction nor a corresponding improvement for every
larger uniformity. The length bound in Section~\ref{sec:bridge}
makes the present argument unsuitable for numerical estimates of
the threshold.

\subsection{The formal statements}

The ancillary project proves both Theorem~\ref{thm:main} and
Theorem~\ref{thm:degree} in Lean~4. Its entry point is
\code{FourRegular.lean}. In \code{Four.direct} the first quantifier
is $\exists n_0\in\mathbb N$. For every $n\ge n_0$ and every finite
set $H$ of finite subsets of $\{0,\ldots,n-1\}$, the hypotheses are
the pairwise intersection bound for distinct members, cardinality four
for each member, and $n^{1481/1000}\le |H|$ over the reals.
The conclusion gives $F\subseteq H$, $F\ne\varnothing$, and the
disjunction $d_F(v)=0$ or $d_F(v)=2$ for every ground-set element.
The statement uses no project-specific predicates.
The variant \code{Four.arbitrary} allows any finite ground type with
at most $n$ elements.

The original file \code{LinearRegular.lean} from~\cite{Wang} is
included unchanged. Its extremal function takes the maximum over
admissible families on the labelled ground set. The declaration
\code{Four.strict} gives the eventual strict bound for this function,
\code{Four.explicit} gives the big-$O$ bound, and
\code{Four.power\_saving} supplies $19/1000$ as the witness to a
positive constant saving. Theorem~\ref{thm:degree} is
\code{Narrow.degree\_direct}, including the bounded orders.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Part of the proof & Lean declaration\\
\midrule
Four-partite degree profile & \code{Sharp.Scale.extract}\\
Grouped rectangles & \code{Peel.supply}\\
Row families and all count estimates & \code{Rows.Main.prepare}\\
Reversible bridge for the decorated columns & \code{Bridge.eventual\_law}\\
Blocks and their simultaneous restrictions & \code{Weave.assemble}\\
Conditional count at a common source & \code{Packet.Book.moment}\\
Walk criterion on indexed states & \code{ColoredWalk.eventual\_walk}\\
Recovery of the original edges & \code{Packet.Book.witness}\\
Uniform threshold given the row estimates & \code{Sharp.transfer}\\
\bottomrule
\end{tabular}
\caption{Correspondence between the argument and the proof files.
The last declaration is applied to \code{Rows.Main.prepare} in
\code{Four.arbitrary}.}
\label{tab:formal}
\end{table}

\paragraph{Order of parameters.}
Table~\ref{tab:formal} lists the main interfaces. The implementation
uses finite inequalities throughout. For instance the bridge uses pairs
of consecutive steps to work on just one side of the graph, and uses
the emitted sets needed for the columns of Section~\ref{sec:wiring}.
To see how the errors implicit in the exponent notation can be fixed,
write $B=2B_*$, a bound on the number of rows of each sign, and take
\[
 \begin{gathered}
 k=10^5(B+1),\qquad \gamma=10^{-5},\qquad
 \zeta=\frac{\gamma}{2000(k+1)},\\
 \alpha=\min(10^{-6},\zeta/100),\qquad
 \varepsilon=\frac{\alpha}{10(2B_*+2)},\qquad
 e=\varepsilon/10^{102}.
 \end{gathered}
\]
These are the choices in \code{Sharp.choose\_scale} and the packet
modules. The initial profile uses tolerance $100e$. The tolerance
$10^{54}(100e)$ for the rectangle step is at most $\varepsilon/100$.
The row estimates use $\varepsilon$, and assembling columns incurs
an exponent allowance $(2B_*+2)10\varepsilon=\alpha$.

With $D_0$ as in Section~\ref{sec:packets}, the formal lower bound on
the initial average degree is $D_*=D_0n^{-\alpha}$. The three
thresholds for deletion are $D_*n^{-\pi_\ell+10\alpha}$, with
$\pi_\ell$ from~\eqref{eq:moment}. The input density for the walk
criterion is $D_*/8$, the time parameter is $n^\tau$, and the
order bound uses $C=5000$. In particular $100\alpha\le\zeta$ before
any lower bound on $n$ is chosen. All thresholds for $n$ can be
taken uniformly in the admissible degree profiles and choices of rows.

\paragraph{Verification and reproducibility.}
The project uses Lean~4.33.1 and Mathlib at revision
\code{0df444a360eaa60ab8c11dca51a86af692955474}.
The source was rebuilt, the endpoint types and axiom dependencies
were inspected, and the project was replayed using \code{leanchecker},
including its \verb|--fresh| mode. The audit traverses all 193 local
modules imported by the entry point or forming the entry point itself.
The only axioms reported for the main results are
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
To reproduce these checks, run the following in the ancillary
directory \code{anc/} with Git, Elan and Python~3.10 or later.
\begin{quote}\small
\begin{verbatim}
python -B fetch_cache.py
lake build
lake env lean Audit.lean
lake env python -B -u verify.py --fresh --jobs 4 --threads 2
\end{verbatim}
\end{quote}
The README describes the checks and their scope. A separate
script, \code{check\_parameters.py}, uses
rational arithmetic to check the choices in Table~\ref{tab:forks}
and selected numerical margins. The proof uses no experimental data
or external numerical certificate.

\paragraph{Methodology and AI assistance.}
The contributor specified the problem, the starting papers, the
research objectives and the requirement of formal verification.
OpenAI Codex (GPT-6) was used extensively to search the literature,
develop the arguments, check potential counterexamples, write this
paper and construct and test the Lean proofs. Separate AI agents
explored approaches, challenged proposed proofs and formalized parts
of the argument. The manuscript text was generated primarily by AI.
The automated checks concern the formal statements. They do not
establish priority or constitute independent human peer review.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\markright{References}

\end{document}